\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=29mm,top=28mm,bottom=29mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,tabularx,array,enumitem,xcolor,fancyhdr,needspace,xurl}
\usepackage{titlesec,tikz}
\definecolor{ink}{HTML}{172F48}
\definecolor{teal}{HTML}{006365}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdfauthor={KazukiMatoya},pdftitle={Weighted Linear Delta-Matroid Intersection in Lean},
 pdfsubject={A deterministic algorithm with certified operation and space bounds},
 pdfkeywords={linear delta-matroid, weighted intersection, blossom algorithm, Lean 4}]{hyperref}
\usepackage{bookmark}
\renewenvironment{abstract}
  {\small\begin{list}{}{\leftmargin=1.2em\rightmargin=1.2em\topsep=1pt}\item[]\textbf{Abstract.}}
  {\end{list}}
\titleformat{\section}{\normalfont\large\bfseries\color{ink}}{\thesection}{.75em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries\color{ink}}{\thesubsection}{.75em}{}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\lean}[1]{\texttt{#1}}
\newcommand{\repo}{https://github.com/tomabou/WeightedLDMI}
\newcommand{\module}[1]{\href{\repo/blob/HEAD/LDMI/#1.lean}{\texttt{#1}}}
\title{Weighted Linear Delta-Matroid Intersection in Lean}
\author{KazukiMatoya}
\date{20 December 2026}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
{\fontsize{21}{25}\selectfont\bfseries\color{ink}Weighted Linear Delta-Matroid\\Intersection in Lean\par}
\vspace{6pt}
{\large A deterministic algorithm with certified operation and space bounds\par}
\vspace{13pt}
{\large KazukiMatoya\par}
\vspace{3pt}
{\small 20 December 2026\par}
\end{center}
\medskip
\begin{abstract}
We give a deterministic algorithm for maximum-weight intersection of two
projected linear delta-matroids represented over a common field. For $n$
public indices and $x,y$ private indices, put $N=n+x+y+1$. The algorithm
uses $O(N^5)$ unit-cost arithmetic, comparison and array operations and
$O(N^3)$ words, including the input. It returns a common optimum and both
projection witnesses or reports infeasibility. The representation field
may have characteristic two. Weights may have either sign and belong to a
separate ordered field. The proof combines principal pivots with a
primal--dual blossom search. Ordered routes force a unique support
matching on the pivot set. A discrete potential can stall once but
cannot stall twice in succession at a fixed site, and one regularity witness per real pair
bounds the total work of rebuilding nested blossoms. The Lean~4 theorem
\href{\repo/blob/HEAD/LDMI/Main.lean}{\texttt{LDMI.weighted\_ldmi}}
relates the answer, operation trace and space charge of the same execution.
\end{abstract}
\medskip
\section{Introduction}\label{sec:intro}

Given two matrices, one can test a proposed common nonsingular principal
submatrix by elimination. Choosing the best common index set is harder.
Even when every index has weight one, a feasible set need not be
extendible one element at a time. With alternating matrices, every
nonsingular principal submatrix has even order. A search must coordinate
several exchanges, and even a combinatorially plausible exchange may fail
because terms in a determinant cancel.

There is a further difficulty in the projected problem. Each matrix can
have private indices invisible to the objective. A common choice of public
indices may require different completions on the two sides. For instance,
give each side a single public index and one private index and use the
alternating block with upper entry $1$. With no twists the only feasible triples are $(\varnothing,\varnothing,\varnothing)$ and $(E,X_1,X_2)$. Changing the public weight
from positive to negative changes both private witnesses. An algorithm
returning only a value misses this part of the search problem.

\subsection{Problem and result}

A delta-matroid consists of a finite ground set and a nonempty family of
feasible subsets satisfying symmetric exchange. For feasible $A,B$
and $e\in A\triangle B$, some
$f\in A\triangle B$, possibly $e$ itself, makes
$A\triangle\{e,f\}$ feasible. We work with matrix presentations
\cite{Bouchet,KW}. A matrix is \emph{alternating} if
$A^{\mathsf T}=-A$ and its diagonal vanishes, including in characteristic
two. Write $A[U]$ for a principal submatrix and put $\det A[\varnothing]=1$.
A twist takes symmetric difference with a fixed set. Projection forgets
private coordinates by existential quantification.

Let $E,X_1,X_2$ be disjoint tagged sets of sizes $n,x,y$. The input on side
$i$ consists of an alternating matrix $A_i$ indexed by $E\sqcup X_i$ over
a common field $\mathbb K$ and a twist $T_i\subseteq E\sqcup X_i$.
For an ordered field $\mathbb W$ let $w:E\to\mathbb W$ and write
$w(X)=\sum_{e\in X} w_e$. The problem is
\begin{equation}\label{eq:problem}
 \max_{X\subseteq E,\ Z_i\subseteq X_i} w(X)
 \quad\text{subject to}\quad
 \det A_i[(X\sqcup Z_i)\triangle T_i]\ne0\quad(i=1,2).
\end{equation}
We use explicit representations and include the private dimensions in
the size. No conversion between the two scalar fields is needed.

\begin{theorem}[Weighted intersection]\label{thm:main}
Put $N=n+x+y+1$. There is a deterministic algorithm for
\eqref{eq:problem} with one fixed control tree for all fields and
dimensions. Given exact field operations and a correct zero test on
$\mathbb K$, and addition, subtraction, halving, zero and comparison on
$\mathbb W$, it returns a maximizing triple $(X,Z_1,Z_2)$ if one exists
and reports infeasibility otherwise. In the unit-cost model of
Section~\ref{sec:cost}, the same execution satisfies
\[
 \begin{aligned}
 \text{number of operations}&\le 1\,500\,000\,(312N)^5,\\
 \text{input words plus peak workspace}&\le 1\,500\,028\,(312N)^3 .
 \end{aligned}
\]
The tree has at most $1\,500\,000$ nodes and each individual scan has
length at most $312N$. All dimensions may vanish. Termination,
determinism and these bounds hold even for nonalternating input matrices.
The optimality and infeasibility guarantees assume alternation.
\end{theorem}

The constants are convenient upper bounds for composition. The operation
count is strongly polynomial in the arithmetic sense, independent of
weight magnitudes, precision and field size. Section~\ref{sec:cost}
distinguishes this statement from a bound on bit operations. Ties need
no perturbation. In particular a successful empty public set is distinct
from failure.

\subsection{Relation to earlier work}

Geelen, Iwata and Murota \cite{GIM} gave an augmenting-path algorithm for
linear delta-matroid parity. Their minimum number of broken pairs detects
whether a feasible union of pairs exists. Maximizing the weight of such
a union introduces a separate optimization problem. Kakimura and Takamatsu
\cite{KT} studied matching under delta-matroid constraints. Koana and
Wahlstr\"om \cite[Theorem~5 and Corollary~6]{KW} obtained randomized
algorithms for weighted intersection of projected linear delta-matroids.
For weights in $\{1,\ldots,H\}$ their bounds, in their size parameter $s$,
are $O(Hs^\omega)$ field operations for the value and
$O(Hs^{\omega+1})$ for search, with high probability over a common field
of size at least $\Omega(s^2)$. Here $\omega$ denotes the matrix
multiplication exponent. Their dependence on $H$ is attractive for small
weights. They ask for a deterministic maximum-cardinality algorithm and
for strong polynomiality of weighted linear delta-matroid parity
\cite[Section~5]{KW}.

Theorem~\ref{thm:main} gives the deterministic cardinality algorithm by
taking $w_e=1$. It also gives a weight-independent operation bound for
the perfect parity version defined below. The algorithm draws on the
buds, tips, grafts and internal searches of Iwata and Kobayashi for
weighted \emph{linear matroid} parity \cite{IK}. In particular, our two
counting arguments have their origins in Lemmas~9.2 and~10.4 of the
preprint version of \cite{IK}. Here the matrix in an exchange need not
have bipartite support. We work with regular principal tests throughout,
including during the replacement of auxiliary coordinates. This gives
a common invariant for arbitrary alternating matrices and for the two
independently projected inputs.
\begin{corollary}\label{cor:parity}
Given one projected linear delta-matroid and disjoint weighted pairs
on its public set, a maximum-weight feasible union of pairs, with a
projection witness, can be found within the bounds of
Theorem~\ref{thm:main} with $y=0$, once the second input below is formed.
\end{corollary}
\begin{proof}
Use as the second matrix the direct sum of blocks
$\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$ on the given
pairs, with zero rows and columns on any unpaired indices. Use the empty
twist. Its regular principal sets are exactly unions of the prescribed
pairs. Place each pair weight on one of its endpoints and assign zero to all remaining vertices. The two objectives agree.
\end{proof}

This is the maximum-weight perfect parity problem, where \emph{perfect}
means that no pair is broken. Ordinary linear matroid independence also
fits the model. Given a column representation $B$, use
$\left(\begin{smallmatrix}0&B^{\mathsf T}\\-B&0\end{smallmatrix}\right)$
and project the row indices. A column set $J$ has a completion $R$ exactly
when $B[R,J]$ is square and nonsingular, equivalently when $J$ is independent.

\subsection{Proof strategy}

The reduction in Section~\ref{sec:reduce} makes the two public choices a
single pair decision. A set of mandatory indices records the twists.
An ordinary state (Section~\ref{sec:state}) consists of a partially
satisfied instance together with a lower bound on every completion.
A search either joins two roots or halts for a dual calculation.
Two points require particular care.

\begin{enumerate}
\item \emph{Which exchanges survive cancellation?}
In Section~\ref{sec:routes}, ordered routes through a blossom rule out
alternative tight matchings on the proposed exchange. A slack identity
then rules out all other support matchings. Before pivoting we split
the single crossing of each affected positive-price blossom. This gives
the even intersections needed to preserve the dual inequalities
(Section~\ref{sec:augment}).
\item \emph{How many times may the search start over?}
There is no uniform positive lower bound on a dual step. Instead we compare
successive stopped forests by an integer score
(Section~\ref{sec:progress}). After a pivot, rebuilding each old blossom
separately with the global bound would lose a factor of $N$. The
regularity witnesses in Section~\ref{sec:internal} charge all those
searches to a single linear budget.
\end{enumerate}

The formalization separates a mathematical transition from the code that
implements it. Section~\ref{sec:cost} shows how both meet in one execution
theorem. The \href{\repo}{companion Lean project} provides the full
proof terms. Section~\ref{sec:artifact} maps the arguments to their entry
points.
\section{Reduction to a minimum-cost pair problem}
\label{sec:reduce}

We will work with a single alternating matrix $M$ on a set of
mandatory vertices $S_0$ and a set of real vertices $V$. A family
$\Pi$ partitions $V$ into unordered \emph{real pairs}. Each vertex
$v\in V$ has a nonnegative cost $c_v\in\mathbb W$, equal to the cost
of its mate $\bar v$. Call a union of real pairs a \emph{pair set}.
Our intermediate problem is
\begin{equation}\label{eq:pairs}
 \min \left\{c(G)=\sum_{v\in G}c_v \ \middle|\
 G\text{ is a pair set},\quad \det M[S_0\cup G]\ne 0\right\}.
\end{equation}
The pairs in $\Pi$ prescribe joint choices. They need not be edges
of the matrix. To handle the twists and projections in
\eqref{eq:problem} we first record two facts about such edges.

\subsection{Support and cancellation}

The support graph of an alternating matrix $C$ has its indices as
vertices and an edge $uv$ for each $C_{uv}\ne0$. Write $C[U,W]$
for the submatrix with row set $U$ and column set $W$, omitting
braces on singleton indices. We identify a
principal restriction with the matrix on the indicated indices,
irrespective of any simultaneous permutation of its rows and columns.
The empty matrix has determinant one and its support has one perfect
matching, the empty matching.

\begin{lemma}\label{lem:support}
Let $C$ and $D$ be alternating matrices on the same finite index set.
If their entries agree on every edge occurring in any perfect
matching of the union of their supports, then $\det C=\det D$.
Nonsingularity of $C$ implies that its support has a perfect
matching, so its order is even. If the support has a unique perfect
matching $N_0$, then
\[
                \det C=\prod_{uv\in N_0} C_{uv}^{\,2}\ne0 .
\]
\end{lemma}
\begin{proof}
Order the indices and expand by permutations. Fixed points give
zero. In every remaining permutation with an odd cycle, reverse
the cycle containing the least index on any odd cycle. This pairs
distinct permutations, since the reversed cycle has length at least
three. Its sign stays fixed and the product of entries changes by
a factor of $-1$. The two terms sum to zero even in characteristic
two.

For a permutation with only even cycles, suppose its term is nonzero
in at least one matrix. Each edge of every cycle belongs to a
perfect matching of the union graph. Start at the chosen edge and
take alternate edges of that cycle and of every other cycle, using
the single edge for a transposition. Thus all factors agree, which
proves the determinant identity. Applying the same construction to
a surviving nonzero term for $C$ proves existence of a matching.
Under uniqueness a nonzero term with only even cycles cannot have a
cycle of length at least four, since shifting the choice on that
cycle gives another matching. Only the transpositions of $N_0$
remain. Each contributes $-C_{uv}C_{vu}=C_{uv}^2$.
\end{proof}

If no support perfect matching uses an edge between the parts of a
partition $I=U\sqcup W$, zeroing the cross entries preserves the
determinant by Lemma~\ref{lem:support}. The determinant is therefore
$\det C[U]\det C[W]$. In particular, if a vertex $t$ has just one
neighbor $b$, every perfect matching uses $bt$. We obtain the
\emph{leaf elimination} identity
\begin{equation}\label{eq:leaf}
            \det C=C_{bt}^{\,2}\det C[I\setminus\{b,t\}].
\end{equation}

\subsection{Twists, signed costs and private coordinates}

Put $P_+=\{e\in E:w_e>0\}$ and make the involutive change of variables
\[
 Y=X\triangle P_+,\qquad
 R_i=Z_i\triangle(T_i\cap X_i),\qquad
 U_i=(T_i\cap E)\triangle P_+ .
\]
Each omission of a positive weight and each inclusion of a negative
one incurs the absolute value of the weight as a loss. Thus
\begin{align}
 w(X)&=w(P_+)-\sum_{e\in Y}|w_e|,\label{eq:loss}\\
 (X\sqcup Z_i)\triangle T_i&=(Y\triangle U_i)\sqcup R_i .\notag
\end{align}
Zero-weight elements remain available.

On side $i$ take a separate copy of $A_i$. For each $e\in U_i$
make its original vertex mandatory and give it a private leaf,
with entry $1$ from the original to the leaf and $-1$ in the
opposite direction. This leaf is the choice vertex for $e$.
For $e\notin U_i$ the original vertex itself is the choice vertex.
Every member of $X_i$ is also a choice vertex. Select all mandatory
vertices and the choices for $Y,R_i$. Eliminating the selected
leaves with their neighbors by~\eqref{eq:leaf} leaves the original
indices $(Y\triangle U_i)\sqcup R_i$ and preserves the determinant.

Pair the two choice vertices for each $e\in E$, at cost $|w_e|$
per endpoint. Pair each private vertex $z\in X_1\sqcup X_2$ with
its own dummy $z'$, at zero cost per endpoint. Add a further
mandatory dummy if
$\epsilon=(|U_1|+|U_2|)\bmod 2$ equals one. On the ordered dummy
vertices use the alternating matrix with every strictly upper
triangular entry equal to one. Take $M$ to be the direct sum of
the two sides and this dummy matrix.

Every even principal restriction of the dummy matrix is nonsingular.
For its positive even order $d$, subtracting consecutive equations
for a kernel vector $z$ gives $z_j+z_{j+1}=0$ for $1\le j<d$.
The first equation now gives $0=z_2+\cdots+z_d=-z_1$, proving
the claim in every characteristic. When both side tests succeed,
the sum of the orders of the two restrictions before leaf elimination,
\[
                |U_1|+|U_2|+2|Y|+|R_1|+|R_2|,
\]
is even by Lemma~\ref{lem:support}. The selected dummy count
$\epsilon+|R_1|+|R_2|$ is therefore even as well. Conversely,
nonsingularity of the direct sum implies both side tests.

We have proved a bijection between feasible triples and feasible
pair sets. The instance has $|\Pi|=n+x+y$ and
$|S_0|=|U_1|+|U_2|+\epsilon\le 2n+1$. Its cost is
\[
                  c(G)=2\bigl(w(P_+)-w(X)\bigr).
\]
From any minimizing $G$, read off $Y,R_1,R_2$ and undo the three
symmetric differences to recover an optimal $X$ and both witnesses.
Infeasibility is preserved in both directions. In the fixed array
layout we reserve a leaf position for every public index on each
side and one position for the extra dummy. Unused positions are
excluded from the mandatory and choice sets, so their entries do
not affect any test in~\eqref{eq:pairs}.

\section{Principal tests and a dual lower bound}
\label{sec:state}

The algorithm first imposes only some of the mandatory vertices.
Its state certifies a feasible choice for that smaller problem and
gives a lower bound for the full one. The key representation
condition will hold for every principal test on the remaining
vertices, including tests that split real pairs.

\subsection{Principal pivots and shears}

For an alternating matrix $C$ on $I$ and a set $L\subseteq I$
with $D=C[L]$ nonsingular, order the indices as $L,\bar L$ and put
\[
 C=\begin{pmatrix}D&B\\-B^{\mathsf T}&E'\end{pmatrix},
 \qquad
 C*L=\begin{pmatrix}
  D^{-1}&-D^{-1}B\\
  -B^{\mathsf T}D^{-1}&E'+B^{\mathsf T}D^{-1}B
 \end{pmatrix}.
\]
Write $C/L=(C*L)[\bar L]$ for the Schur complement.
The principal pivot exchanges $x_i,y_i$ at $i\in L$ in the graph
of $y=Cx$. Indeed, solving $y_L=Dx_L+Bx_{\bar L}$ for $x_L$
and substituting gives exactly the displayed matrix.
This exchange preserves $x^{\mathsf T}y=0$. Testing the resulting
quadratic form on unit vectors and their pairwise sums shows that
$C*L$ is alternating, including in characteristic two.

The restriction $C[Z]$ is singular precisely when the graph contains
a nonzero pair with $x_{\bar Z}=0$ and $y_Z=0$, by extending a
kernel vector by zero. Exchanging coordinates interchanges these
zero conditions on $L$. Hence
\begin{equation}\label{eq:pivot}
 \det (C*L)[Z]\ne0\quad\Longleftrightarrow\quad
                  \det C[L\triangle Z]\ne0 .
\end{equation}
When defined, $(C*L)*Z=C*(L\triangle Z)$, since two exchanges
cancel on the overlap. The block formula also shows that restriction
to a set containing $L$ commutes with pivoting on $L$. Block
elimination for $Z\subseteq\bar L$ gives
$\det C[L\cup Z]=\det C[L]\det(C/L)[Z]$.
With $L=\{b,t\}$ and $\gamma=C_{bt}\ne0$, the formulas specialize
for $u,v\notin L$ to
\begin{gather*}
 (C*L)_{bt}=-1/\gamma,\qquad
 (C*L)_{bu}=C_{tu}/\gamma,\qquad
 (C*L)_{tu}=-C_{bu}/\gamma,\\
 (C/L)_{uv}=C_{uv}+(C_{ub}C_{tv}-C_{ut}C_{bv})/\gamma .
\end{gather*}

A \emph{shear} with source $y$ replaces every coordinate vector $e_x$
by $e_x+\lambda_x e_y$, where $\lambda_y=0$, and applies the resulting
basis change on both axes. Its matrix is
$C'=(I+e_y\lambda^{\mathsf T})^{\mathsf T}C(I+e_y\lambda^{\mathsf T})$.
On any set containing $y$ the shear restricts to an invertible
congruence. The next lemma handles a source outside the test.

\begin{lemma}\label{lem:shear}
Suppose $C[X]$ is nonsingular and $y\notin X$. If
$C[(X\setminus\{x\})\cup\{y\}]$ is singular for each $x\in X$
with $\lambda_x\ne0$, then $C'[X]$ is nonsingular.
\end{lemma}
\begin{proof}
Let $D=C[X]$ and $v=D^{-1}C[X,y]$. For the alternating form on
$X\cup\{y\}$, the vector $e_y$ has the same pairings with the
vectors indexed by $X$ as $v$ supported on $X$. Both self-pairings
are zero. Thus replacing $x$ by $y$ in the test is equivalent to
replacing $e_x$ by $v$ in the basis for $D$. This change of columns
has determinant $v_x$, so the exchanged test has determinant
$v_x^2\det D$. The hypothesis implies $v_x=0$ on the support of
$\lambda_X$. Consequently $\lambda_X^{\mathsf T}v=0$ and
$I+v\lambda_X^{\mathsf T}$ has inverse $I-v\lambda_X^{\mathsf T}$.
The same pairing calculation identifies $C'[X]$ with the congruence
of $D$ by this invertible matrix.
\end{proof}

\subsection{The ordinary state}

Let $S\subseteq S_0$ be the remaining mandatory vertices, called
roots in a global search. Write $D_0=S_0\setminus S$ and let $F$
be the current pair set. The live alternating matrix $C$ is indexed
by $S\sqcup V\sqcup T$, where $T$ consists of the auxiliary pairs
introduced below. We require, for every $Z\subseteq S\sqcup V$,
\begin{equation}\label{eq:repr}
 \det C[T\cup Z]\ne0\quad\Longleftrightarrow\quad
        \det M[(D_0\cup F)\triangle Z]\ne0 .
\end{equation}
The equivalence includes singular tests. Its quantifier makes it
possible to apply~\eqref{eq:pivot} again after an augmentation.

A \emph{blossom} $H$ is a vertex set with its own auxiliary pair,
a tip $t_H\in H$ and a bud $b_H\notin H$. Different blossoms have
disjoint auxiliary pairs. The blossoms are laminar, and each has
nonempty real support with
\[
 H=\left(\bigsqcup_{\pi\in\Pi,\,\pi\subseteq H}\pi\right)
     \sqcup\{t_H\}
     \sqcup\bigsqcup_{K\subsetneq H}\{b_K,t_K\},
\]
where $K$ ranges over live blossoms. In particular the bud lies in
all strict ancestors and in no other blossom. These rules allow
nested blossoms with identical real support during rebuilding.
For every blossom impose the \emph{normality} conditions
\begin{equation}\label{eq:normal}
 C_{b_Ht_H}\ne0,\qquad
 C[t_H,\bar H\setminus\{b_H\}]=0,\qquad
 C[b_H,H\setminus\{t_H\}]=0 .
\end{equation}
Here complements are in the live set. In $C[T]$ the tip of a
minimal blossom sees only its bud. Repeated leaf elimination from
the inside out proves that $C[T]$ is nonsingular. Hence the empty
test in~\eqref{eq:repr} gives $\det M[D_0\cup F]\ne0$.

For a vertex $u$ keep a value $a_u\in\mathbb W$ and for a blossom
$H$ a price $q_H\in\mathbb W_{\ge 0}$. Put
\[
 Q_{uv}=\sum_{H:\,|\{u,v\}\cap H|=1}q_H \quad(u\ne v),
 \qquad Q_{uu}=0,\qquad \sigma_{uv}=a_u+a_v-Q_{uv}.
\]
This distance is the sum of nonnegative cut distances and satisfies
the triangle inequality. Equivalently, connect each blossom to
its immediate ancestor, or to a common root if maximal, by an edge
of length $q_H$. Attach each vertex at zero length to its smallest
containing blossom or to the common root. The path length is
$Q_{uv}$. The dual conditions are
\begin{equation}\label{eq:dual}
\begin{aligned}
 a_u+a_v&=
 \begin{cases}
    2c_u & \{u,v\}\cap F=\varnothing,\\
   -2c_u & \{u,v\}\subseteq F
 \end{cases} &&(\{u,v\}\in\Pi),\\
 a_{b_H}+a_{t_H}&=q_H &&(\text{every blossom }H),\\
 \sigma_{uv}&\ge0 &&(C_{uv}\ne0).
\end{aligned}
\end{equation}
Only edges require nonnegative slack. Call an edge \emph{tight} if
its slack is zero. An \emph{ordinary state} consists of the data
and invariants of this subsection. It may have zero-price blossoms.
Initially $F=T=D_0=\varnothing$, $S=S_0$ and $C=M$. Set $a_v=c_v$
on $V$ and $a_s=0$ on $S$. These choices satisfy all the invariants.

\subsection{The cut inequality and optimality}

Write $a(Z)=\sum_{v\in Z}a_v$ and define the tax
$\tau(Z)=\sum_H\eta_Hq_H$, where $\eta_H=|H\cap Z|\bmod 2$.
A matching is \emph{tight} if it uses tight edges and crosses each
positive-price blossom at most once. For a support perfect matching
$N_0$ on $Z$ let $k_H$ count its edges crossing $H$. Counting
vertices in $H\cap Z$ gives $k_H\equiv\eta_H\pmod 2$ and
$k_H\ge\eta_H$. Summing the edge slacks yields
\begin{equation}\label{eq:tax}
 a(Z)-\tau(Z)
   =\sum_{uv\in N_0}\sigma_{uv}
      +\sum_H(k_H-\eta_H)q_H\ \ge 0 .
\end{equation}
This identity needs only the edge inequalities and nonnegative
prices. Equality holds exactly when $N_0$ is tight. As the left
side is independent of the matching, one tight perfect matching
makes every support perfect matching tight. Consequently a unique
tight perfect matching implies nonsingularity. Conversely,
nonsingularity implies~\eqref{eq:tax} by Lemma~\ref{lem:support}.

\begin{proposition}\label{prop:lower}
In an ordinary state, every feasible pair set $G$ satisfies
\begin{equation}\label{eq:lower}
                    L=c(F)-a(S)\le c(G).
\end{equation}
When $S=\varnothing$, the current $F$ is optimal.
\end{proposition}
\begin{proof}
Take $Z=S\sqcup(F\triangle G)$. Then
$(D_0\cup F)\triangle Z=S_0\cup G$, so
$C[T\cup Z]$ is nonsingular by~\eqref{eq:repr}.
Each blossom meets $T\cup Z$ in its tip and complete pairs,
giving $\tau(T\cup Z)=\sum_Hq_H=a(T)$. Moreover
$a(F\triangle G)=c(G)-c(F)$ by the pair equalities.
Substitution into~\eqref{eq:tax} proves~\eqref{eq:lower}.
If $S=\varnothing$, the empty principal test already gave feasibility
of $F$, and the lower bound equals its cost.
\end{proof}
\subsection{The algorithm at a glance}\label{sec:schedule}

We describe the algorithm with early exits. Its implementation uses
fixed scans and leaves a final answer unchanged for the remaining
iterations. Set
\[
             m=52n+50(x+y)+5 .
\]
This is the number of available coordinate positions, including
temporaries. Its derivation and the supply of fresh positions are given
in Sections~\ref{sec:progress} and~\ref{sec:cost}. The fixed enumeration takes the two sides, the dummies,
the buds and their copies, then the tips and their copies. Each side
lists public choices, private indices, then reserved public positions.
For $e\in U_i$ the original vertex and its leaf exchange positions.
Within a tag we use input order. A scan selecting an arbitrary
eligible index keeps the last one found. This applies to a fresh bud,
an exposed zero-price blossom to expand or a minimal pending blossom.
The explicit minimum rules for contacts and growth take precedence.

A \emph{site} is the entire live set or the interior $D$ of a
positive-price blossom awaiting removal. In the first case its roots
are $S$ and its blossoms are all live blossoms. In the second case its
sole root is $t_D$ and its blossoms are the strict descendants of $D$.
The site splits into singleton roots, maximal site blossoms together
with their buds, and the real pairs left over. Indeed, each site
blossom lies below a unique maximal one, and the defining membership
rule places its two auxiliary vertices in the corresponding block.
No real pair is split by a block. The bud $b_D$ lies outside the
internal site.

A search uses additional route data on the blossoms of its site.
Call a search followed by the decision or dual step it prescribes
a \emph{round}. The following procedure uses the same round at both
kinds of site.

\begin{center}
\begin{minipage}{.97\linewidth}
\hrule\smallskip
\textbf{Algorithm 1}\quad Weighted intersection with private witnesses
\smallskip\hrule\medskip
\begin{enumerate}[label=\arabic*.,leftmargin=1.7em,itemsep=3pt]
\item Reduce the input to~\eqref{eq:pairs} and initialize the ordinary state.
\item If $S=\varnothing$, go to line 5. Search globally. If this returns
an augmenting set $P$, go to line 3. Otherwise form the width candidates
of Section~\ref{sec:dual}. Return failure if the list is empty.
Take the minimum dual step, discard the forest and repeat line 2.
\item Split crossings, pivot and repair (Section~\ref{sec:augment}).
This removes the two roots in $P$ and toggles $F$ on $P\cap V$.
Mark every surviving blossom as pending.
\item While the pending list is nonempty, choose an inclusion-minimal
member $D$. At this same $D$ repeat the single-root search and minimum
dual step until $q_D=0$. Expand $D$ and remove its label. Newly
created blossoms do not join the list. When the list is empty, return to line 2.
\item Decode $F$ and return the triple.
\end{enumerate}
\medskip\hrule
\end{minipage}
\end{center}

The separation between the ordinary state and the route data is essential.
The pivot restores the former after repair. The internal searches restore
the latter, starting from the innermost pending blossoms. Thus no search
uses a route invalidated by the pivot. A single-root search cannot
return an augmentation, and its enclosing price supplies a finite width.
\section{Ordered routes and the search forest}\label{sec:routes}

An augmenting set must survive cancellation in the representation
field. To see the difficulty, take the alternating matrix with upper
entries $C_{12}=C_{13}=C_{24}=C_{34}=1$ and $C_{14}=C_{23}=0$.
It has two perfect matchings in its support and two equal rows.
Even if all four edges are tight, the matrix is singular.
We will force a single matching by choosing an order in which an
edge may leave each blossom. The order must also constrain matchings
that try to leave the blossom several times.

\subsection{Routes with holes}

Let $U$ be a set of live vertices, $Z\subseteq U$ a set of \emph{holes}
and $N$ a perfect matching of $U\setminus Z$ by tight edges.
Write $N[A]$ for its edges internal to $A$ and $\delta(A)$ for the
cut of $A$ in the entire live graph. Define
\begin{equation}\label{eq:route-h}
 h_A(Z,N)=|Z\cap A|+|N\cap\delta(A)|
          =|U\cap A|-2|N[A]|.
\end{equation}
Thus a hole already counts as an edge to the exterior. Relative to a
specified family of blossoms, the pair $(Z,N)$ is \emph{admissible}
if $h_A(Z,N)\le 1$ at every positive-price member $A$.
It is \emph{sharp} if $h_A(Z,N)=1$ at every member met by $U$,
including members of price zero.

To route through a blossom $H$, use a totally ordered set
$B_H\subseteq H\setminus\{t_H\}$ containing every vertex other
than $t_H$ incident with an edge leaving $H$. This test uses all
nonzero entries, even outside the site of an internal search.
Keep the full order when boundary edges disappear. For each
$x\in B_H$ store a set $R_H(x)\subseteq H$ with the following
properties.
\begin{enumerate}
\item It contains $x$ and $t_H$. Apart from $t_H$ it is a union of
real and auxiliary pairs. It includes the auxiliary pair of every
strict descendant it meets.
\item Relative to the strict descendants of $H$, there is exactly one
admissible $(Z,N)$ on $R_H(x)$ with
$Z\subseteq\{y\in B_H:y\succeq x\}$.
It has $Z=\{x\}$ and is sharp.
\end{enumerate}
Call this the \emph{route condition}. The order in this definition
is local to $H$. The algorithm stores the sets and order.
The specified matchings certify their properties and need not be
stored. A singleton has itself as its only route, with empty matching.

We call a blossom \emph{equipped} when it satisfies the route and
boundary conditions together with three further invariants. Its set
$B_H$ contains a real vertex, its real support strictly contains the
real support of each strict descendant, and it has the fixed-hole
property of Lemma~\ref{lem:fixed-hole} below. During a global search
all blossoms are equipped. In a search inside $D$ we require this
only of the strict descendants of $D$. In particular no current
route of $D$ itself will be used.

\begin{lemma}[Transport]\label{lem:route-transport}
Suppose $H$ has routes, and its vertices and strict descendants
correspond bijectively to those after an operation, preserving membership,
pairings and tip designations.
Suppose also that internal tight adjacency is unchanged, every
positive-price strict descendant stays positive, and the new
non-tip boundary is contained in the old $B_H$. Then one may keep
the entire order and routes of $H$. Its own price may change.
\end{lemma}
\begin{proof}
A candidate matching and its holes pull back with the same values
of~\eqref{eq:route-h}. Every new admissible candidate was admissible
before. Conversely the old specified matching is sharp even for a
descendant that becomes positive. The same reasoning transports a
witness with one prescribed hole, and the assertions on real
vertices are invariant under the relabeling.
\end{proof}

Two rules for using a route will be useful. Restrict $(Z,N)$ to
$U\cap A$ by keeping $N[A]$ and declaring
\[
 Z_A=(Z\cap A)\cup\{y\in A:yw\in N\text{ for some }w\notin A\}.
\]
Equation~\eqref{eq:route-h} gives
$h_K(Z_A,N[A])=h_{K\cap A}(Z,N)$, so the constraints for
$K\subseteq A$ survive restriction.
Suppose $(Z,N)$ is admissible for the strict descendants of $H$, $U\cap H=R_H(x)$, the original holes in $H$ belong to $B_H$
and $t_Hb_H\notin N$. Then every restricted hole lies in $B_H$ by the
boundary condition. If none precedes $x$, the route condition
forces the sole hole $x$ and the internal matching.

Second, if no edge of $N$ joins a part of $U$ to its complement,
each $h_K$ is the sum of its contributions from the two parts.
One may remove a fully determined part and use the same upper
bounds on the remainder to prove uniqueness. Other edges of the
tight graph may still join these parts. Existence will be checked
by exhibiting a sharp matching on the full set.

\subsection{Three operations on the matrix}

At a site the \emph{top blossoms} are the maximal blossoms being
searched. These are the globally maximal ones in a global search
and the maximal strict descendants of $D$ in an internal search.
A block is a singleton root, a top blossom together with its bud,
or an exposed real pair. All matrix operations below act on the
entire live matrix. Throughout these operations $S,F$, the values of
old real vertices and roots, and the prices of surviving old blossoms
stay fixed.

\paragraph{Insertion.}
Take a nonempty union $U$ of nonroot blocks and a tight edge $rg$
in the site with $r\notin U$, $g\in U$. Introduce a fresh bud $b$
and tip $t$ and form $H=U\cup\{t\}$ with $q_H=0$. Both new
vertices belong to $D$ and all its ancestors for an internal
search, and to no other old blossom. This is a laminar extension
since each old non-enclosing blossom together with its bud is
either contained in $U$ or disjoint from $U$.

For old $x\notin U$, $y\in U$, the new distances satisfy
\[
 Q_{xy}=Q'_{xy}=Q'_{xb}+Q'_{by},\qquad Q'_{bz}=Q'_{tz}
 \quad\text{for every old }z.
\]
Indeed, on each old cut the membership of $b$ agrees with that of
$y$ for an enclosing cut, with that of $x$ for a cut inside $U$,
and with that of $y$ for a disjoint cut. The new cut has price zero.
Set $a_b=Q'_{rb}-a_r=a_g-Q'_{bg}$ and $a_t=-a_b$.
Extend $C$ by setting
\[
 \widetilde C_{bt}=\gamma=C_{rg},\qquad
 \widetilde C_{by}=C_{ry},\qquad
 \widetilde C_{xt}=C_{xg}.
\]
Complete by alternation and fill all other new entries with zero.
The pivot $C'=\widetilde C*\{b,t\}$ is defined, since
$\gamma\ne 0$. The two-coordinate pivot formula gives
\begin{equation}\label{eq:wrap}
\begin{aligned}
 C'_{bt}&=-1/\gamma,& C'_{bx}&=-C_{xg}/\gamma,&
 C'_{ty}&=-C_{ry}/\gamma,\\
 C'_{by}&=C'_{tx}=0,&
 C'_{xy}&= C_{xy}-C_{xg}C_{ry}/\gamma .
\end{aligned}
\end{equation}
Old entries on the same side do not change. In particular
$C'_{rb}=1$, $C'_{tg}=-1$, $C'[r,U]=0$, and $g$ loses every
edge to the old exterior.

\begin{lemma}[Insertion and expansion]\label{lem:wrap}
Insertion preserves the ordinary state invariants. Conversely one
may expand a zero-price blossom $H$ by taking the Schur complement
of its auxiliary pair and discarding $H$ and the pair. In both
operations all surviving old blossoms other than strict ancestors
of $H$ retain their routes.
\end{lemma}
\begin{proof}
Eliminating $\{b,t\}$ from $C'$ gives back $C$, by involutivity.
Thus every regularity test that includes all auxiliaries is
preserved when the new pair is included. The distance equalities
and tightness of $rg$ imply
\begin{equation}\label{eq:wrap-slack}
 \sigma'_{bx}=\sigma_{xg},\qquad
 \sigma'_{ty}=\sigma_{ry},\qquad
 \sigma'_{xy}=\sigma_{xy}=\sigma_{xg}+\sigma_{ry}.
\end{equation}
The new pair is tight. A nonzero correction in~\eqref{eq:wrap}
uses two old edges and hence two nonnegative slacks. In particular
a change in tight adjacency between $x$ and $y$, even by
cancellation, requires that $xg$ and $ry$ were both tight edges.

For an old strict ancestor $A$, the bud has $C_{b_Ag}=0$ and its
forbidden entries stay zero. Its tip and every old exterior point
are on the same side of $U$. For any other old blossom $A$, its
block $A\cup\{b_A\}$ lies entirely on one side. If inside,
$C_{rt_A}=0$, and if outside, $C_{t_Ag}=0$. Hence the old tip
acquires no forbidden edge. The same argument applies to any
non-tip vertex of $A$ with no previous exterior edge. The copied
entries and corrections involving that vertex vanish. Thus the
internal tight graph is unchanged and Lemma~\ref{lem:route-transport}
applies. The normal form of the new pair follows directly
from~\eqref{eq:wrap}.

For expansion write $b=b_H$, $t=t_H$. Now $C_{bt}\ne0$ by
normality. Removing $b,t$ from all ancestors preserves laminarity
and the regularity tests by Schur complementation. The only possible
correction, for $x\notin H\cup\{b\}$, $y\in H\setminus\{t\}$, is
\[
 C'_{xy}=C_{xy}+C_{xb}C_{ty}/C_{bt},\qquad
 \sigma'_{xy}=\sigma_{xy}=\sigma_{xb}+\sigma_{ty}.
\]
The second equality follows by the same cut decomposition with
$q_H=a_b+a_t=0$. This proves dual feasibility. An ancestor bud
has $C_{b_A b}=0$ and its tip and exterior are on the same side.
Every other surviving blossom $A$ lies with its bud on one side.
Its tip has $C_{tt_A}=0$ if inside and $C_{t_A b}=0$ if outside.
As before, absence of an exterior edge for any non-tip vertex of
$A$ kills the corresponding correction. The transport lemma
therefore applies also to expansion, independently of how long
ago the blossom was inserted.
\end{proof}

\paragraph{Forward growth by grafting.}
We use the graft operation of Iwata and Kobayashi~\cite{IK} in
an in-place form. Suppose a positive-price top blossom $H$ with
bud $b$ and tip $t$ is reached from $r\notin H\cup\{b\}$ by a
tight edge $rb$. For each $y\in H$ add
$-C_{ry}/C_{rb}$ times column $b$ to column $y$ and perform the
same operations on rows. All other coordinates and all dual
variables remain in place. For $x\notin H$, $y\in H$,
\begin{equation}\label{eq:graft-cross}
 C'_{xy}=C_{xy}-C_{xb}C_{ry}/C_{rb},\qquad C'[r,H]=0 .
\end{equation}

\begin{lemma}[Graft]\label{lem:graft}
This operation preserves the ordinary state and the routes of $H$,
its descendants and the blossoms disjoint from its block.
A change of tight adjacency across~\eqref{eq:graft-cross} requires
both $xb$ and $ry$ to have been tight edges.
\end{lemma}
\begin{proof}
Every test including all auxiliaries undergoes an invertible
congruence since it contains $b$. The bud row itself is unchanged,
and the coefficient for $t$ is zero. The only possible internal
changes involve $t$. For $y$ with nonzero coefficient,
\[
 a_y-a_b\ge q_H+Q_{ty},\qquad
 a_t+a_y-Q_{ty}\ge 2q_H>0.
\]
Indeed $Q_{ry}=Q_{rb}+q_H+Q_{ty}$, $rb$ is tight and
$a_t+a_b=q_H$. Thus internal tight adjacency is unchanged.
Across the cut we have $\sigma_{xy}=\sigma_{xb}+\sigma_{ry}$,
by decomposing both $Q_{xy}$ and $Q_{ry}$ through $b$.
This proves the last assertion and dual feasibility.
For an enclosing blossom $A$ we have $C_{b_A b}=0$, and
neither its tip nor the exterior receives a multiple of $b$.
A descendant tip has zero coefficient and no edge to $b$.
A disjoint blossom's tip has no edge to $b$ either. These facts
preserve normality. For a non-tip vertex with no external edge in
a descendant or disjoint blossom, the same zeros prevent new
external edges. In $H$ itself a previously interior non-tip vertex
has zero coefficient and retains its old exterior entries.
Apply Lemma~\ref{lem:route-transport}.
\end{proof}

\subsection{Forest invariants and choice of the next operation}

Start by expanding zero-price top blossoms as long as possible,
including any newly exposed ones. A global search has roots $S$.
A search in $D$ has the single root $t_D$, with $b_D$ outside its
site. Only the singleton roots are initially reached. A reached
nonroot block $K$ consists of a top blossom $H$ and its bud and
has the following orientation.
\[
\begin{array}{c|cc}
 &\text{entry side}&\text{outlet side}\\ \hline
 \text{forward}&\{b_H\}&H\\
 \text{reverse}&H\ (q_H>0)&\{b_H\}\\
 \text{root }s&\text{absent}&\{s\}
\end{array}
\]
On a blossom side the selectable vertices are $B_H$, and on a
singleton the unique vertex is selectable. Denote their routes
on entry and outlet sides by $I_K(y)$ and $J_K(x)$, respectively.
The selectable outlet vertices are \emph{active}. Every edge
between two reached blocks uses selectable endpoints, by normality
and the boundary condition. The distinction between an entire
outlet and its active vertices will matter for the dual step.

Maintain a total order $\prec$ of active vertices extending each
local outlet order. Each reached nonroot $K$ has a parent point
$p_K$, active in its parent block, and a selected entry $e_K$.
The following are the \emph{parent conditions}.
\begin{enumerate}
\item The point $p_K$ precedes every active vertex of $K$.
The vertex $e_K$ is the first selectable entry tightly adjacent
to $p_K$.
\item There is no tight edge from $p_K$ to the outlet side of $K$,
or from any active vertex preceding $p_K$ to any vertex of $K$.
\end{enumerate}
Following parents strictly decreases the active order and ends at a
root. At every iteration apply the following priority rules afresh.
\begin{enumerate}
\item A \emph{contact} is a tight edge between active vertices of
distinct blocks. Choose the lexicographically first such pair
$(u,v)$, with $u\prec v$. For different roots return the union
of the two chains described below. For a common root merge the
two arms as described in Section~\ref{sec:route-merge}.
\item If there is no contact, take the earliest active $r$ with a
tight edge to an unreached vertex of the site. Take the first such
neighbor in the fixed coordinate order and grow to its block.
\item If neither operation applies, return the stopped forest.
\end{enumerate}
The coordinate order in the second rule chooses a block. The
following entry rule is applied to that whole block.

\paragraph{Growth.}
For an exposed real pair $\{g,x\}$, with $g$ the selected
neighbor, insert around the pair using $rg$ and orient the result
forward. The only listed outlet is $x$, with route $\{t,g,x\}$.
The new tip has a tight edge to $g$, and $g$ has lost every
exterior neighbor. The sole possible hole is $x$ by parity, so
this is a valid route. For an unreached blossom $H$, use a forward
graft if $rb_H$ is tight. Otherwise orient the block in reverse
without changing the matrix, choosing the earliest tightly
adjacent entry in $B_H$. Such an entry exists since $r$ is outside
the block. All unreached top blossoms have positive price, since
new blossoms are reached on creation. In all cases set the parent
point to $r$ and append the newly active vertices in local order.

For forward growth the bud is the only entry, and the row of $r$
on the outlet is zero by~\eqref{eq:wrap}
or~\eqref{eq:graft-cross}. In reverse growth the tight edge to
the outlet is absent by the rule itself. An active point $z\prec r$
had no tight edge to this block. The two-factor tests in
Lemmas~\ref{lem:wrap} and~\ref{lem:graft} prevent it from
acquiring one, including to a newly copied bud
by~\eqref{eq:wrap-slack}. Old reached blocks retain their mutual
entries, and the new active points follow all old parent points.
This proves the parent conditions after growth.

\subsection{Forcing the two arms}

A descending chain begins with an outlet route. Each step to a
child $K$ uses the preceding outlet route designated at $p_K$,
the edge $p_Ke_K$, and the entry route $I_K(e_K)$. The last
outlet route is designated at the specified endpoint. Chains
refer to unions of vertex sets, regardless of the direction in
which they are described. The connecting edges specify witnesses.
Admissibility in the next three lemmas refers to the blossoms of
the site.

\begin{lemma}[Forcing the first step]\label{lem:head}
Fix an admissible matching with holes on a remaining set. Suppose this set meets a block $L$ only in $J_L(p)$ and
takes the route $I_K(e_K)$ on the entry side of a child $K$ with
$p=p_K$. Suppose original holes in $J_L(p)$ are selectable and
strictly later than $p$. Assume no active point in $J_L(p)$ preceding
$p$ has a tight edge to the remaining set outside $L$, and the
only such destinations for $p$ are on the entry side of $K$.
Then the two routes are matched internally by their specified
matchings together with $pe_K$. They contain no original holes.
\end{lemma}
\begin{proof}
If the outlet is a blossom its bud is absent. Restriction therefore
leaves only selectable holes, all at or after $p$. The route forces
the sole restricted hole $p$. The singleton case gives the same
conclusion. Because $p$ is not an original hole, it must match a
vertex $y$ of the given entry side. A blossom entry has positive
price, so this edge exhausts its allowance in~\eqref{eq:route-h}.
There is no other crossing or original hole there, including no
tip--bud edge. The point $y$ is selectable and no earlier than
$e_K$. Thus restriction forces $y=e_K$ and the specified matching.
For a singleton entry this is immediate. All vertices of the two
routes have now been accounted for.
\end{proof}

The entry argument alone also applies to an edge from a freshly
inserted tip whose tight neighbors on that side are exactly those
of the old parent point.

\begin{lemma}[Root chain]\label{lem:rootchain}
For any active $x$ the chain from its root $s$ to $x$ consists of
$s$ and a union of pairs including the auxiliary pair of every
site blossom it meets. With the sole hole fixed to $x$ it has a
unique admissible matching, and this matching is sharp.
\end{lemma}
\begin{proof}
Every traversed nonroot contributes both sides. The specified
matchings and parent edges leave exactly $x$ as a hole. Restriction
gives a single hole on each blossom side and sharpness on its
touched descendants. Uniqueness follows by removing the first step
repeatedly with Lemma~\ref{lem:head}. Indeed parent points strictly
increase, so all blocks after the next child are forbidden to
active vertices no later than the current parent. The last outlet
route has the prescribed hole and hence its unique matching.
\end{proof}

\begin{lemma}[Two arms]\label{lem:twoarms}
Take two block-disjoint descending chains ending at the endpoints
$u\prec v$ of the selected contact. Each begins with just its
outlet route. On their union there is a unique admissible matching
without holes, and it is sharp.
\end{lemma}
\begin{proof}
Use the specified route matchings, parent edges and $uv$.
Each used blossom side has exactly one restricted hole at its
designated point. Restricting again proves sharpness for every
descendant met by the union.

For uniqueness, every parent point on the two chains precedes
$u$. This follows on the first chain from increasing order. On
the second, if the last parent existed and were at or after $u$,
the edge $uv$ to its child's outlet would violate a parent condition.
Suppose at least one step remains. The earlier of the two initial
designated points is then a parent $p$. All later blocks on either
chain have parents strictly after $p$ except its immediate child.
The opposite initial block has only its outlet present. An edge
from an active point at or before $p$ to that outlet, if tight,
would be a contact earlier than $uv$. Thus Lemma~\ref{lem:head}
applies. Removing the two determined routes leaves the child's
outlet as the new first route, reducing the total number of steps
by one with the same forest and choice of contact.

At zero steps only $J(u)$ and $J(v)$ remain, suppressing block
subscripts. No selectable point before $u$ in the first route can
cross by a tight edge. Restriction forces $u$ to be the sole
crossing endpoint there. Its partner cannot precede $v$ by the
choice of contact. Restriction on the other side forces $v$ and
its internal matching as well.
\end{proof}

For distinct roots take both chains from their roots. Their union
$P$ contains precisely two roots and is otherwise a union of pairs,
including the auxiliary pair of each blossom it meets.
Lemma~\ref{lem:twoarms} gives the unique tight perfect matching and
one crossing of each touched blossom, even at price zero.
The dual equality for this matching forces every support perfect
matching to be tight. Consequently the support matching is unique
and $C[P]$ is nonsingular. This is the augmenting set returned by
the search. An internal search cannot return such a set because
it has only one root.

\subsection{Merging a contact in one tree}\label{sec:route-merge}

Let $K_0$ be the last common block of the parent chains to $u,v$.
The two portions strictly below $K_0$ are the arms. Let $c,d$
be the active points of $K_0$ leading to the arms, using the
contact endpoint itself on an empty arm. All references to
parent points, orders and the minimum contact in this construction
use the forest \emph{before} insertion.

\begin{enumerate}
\item If $c=d$, set $r=c$ and take for $U$ the union of all blocks
on the arms. Both arms are nonempty. Otherwise a contact from $r$
would go to a child's outlet or to a block whose parent is later
than $r$. Let $g,h$ be the selected entries of the first blocks
on the $u$-arm and $v$-arm, respectively.
\item If $c\ne d$, also include $K_0$ in $U$. Having two distinct
active points makes $K_0$ a forward nonroot block.
Set $r=p_{K_0}$ and $g=e_{K_0}$, its bud. One arm may be empty.
\end{enumerate}
In either case $U$ contains at least two nonroot blocks and $rg$
is a tight parent edge. Insert $H=U\cup\{t\}$ using this edge
and orient the new block forward with parent point $r$ and entry
$b$. Outside children keep their old parent points, now owned by
the new block whenever those points lie in $U$.

\paragraph{Ordering the new outlets.}
Keep all active points in their original order. Append the
selectable entry vertices of the merged blocks in \emph{decreasing}
order of their parent points, preserving each local entry order.
The only tie between different blocks occurs at the first two
entries when $c=d$. Indeed parents increase strictly along an arm,
and after divergence the arms share no block. For this tie
append both portions before their selected entries, then $g,h$,
then both portions after their selected entries, taking the
$u$-arm first within each portion. Denote this temporary order by
$\preceq_*$. Omit $g$ and restrict to $H$ to obtain $B_H$.

This list covers the boundary. Any new exterior edge of a point
$y\in U$ requires an old exterior edge or a nonzero $C_{ry}$
by~\eqref{eq:wrap}. Either makes $y$ selectable in its old block,
and $g$ loses all exterior edges. A forward constituent contributes
a real active point. If all constituents are reverse, each of at
least two entries contributes a real point before $g$ is omitted.
Thus $B_H$ contains a real point. Each constituent has a real
pair, so the new real support strictly contains that of every
descendant.

\paragraph{Preservation of parents.}
All constituent parent points are at or after $r$, so all old
active points in $U$ follow $r$. An earlier active point than $r$
had no tight edge to $U$ and acquires none to the new block
by~\eqref{eq:wrap-slack}. The new parent edge is tight and
$C'[r,H]=0$. For any old active $y\in U$, the edge $ry$ was
absent or nontight, by the parent conditions at the old block of
$y$. Thus no tight adjacency from $y$ to an outside child, or to
any other outside block, changes by~\eqref{eq:wrap-slack}.
The new points come last. This proves the parent conditions,
including those excluding earlier points. In particular there is
still a forest.

\paragraph{Constructing the new routes.}
On $U$ all tight adjacencies are unchanged. Every old site
blossom met by $U$ is a strict descendant of $H$, with unchanged
price and interior. Thus admissibility for the descendants supplies
all the old blossom bounds on the two arms. From $t$ into $U$
the tight neighbors are exactly the old tight neighbors of $r$.
For $c=d$ these lie only on the two first entry sides. For
$c\ne d$ the only such neighbor is $g$. In the latter case include
$t,g$ in every route with the forced edge $tg$, and begin the
remaining description on the outlet side of $K_0$.

For an old active $x$ in $U$, descend along just the arm leading
to its block $K$, ending with $J_K(x)$. If $c=d$, begin at $t$
with the edge to that arm's first selected entry. If $c\ne d$,
use the outlet route in $K_0$ leading to that arm, or just
$J_{K_0}(x)$ when $K=K_0$.

For a newly active $x$ on the old entry side of $K$, call its
arm B and the opposite arm A. Here $K\ne K_0$, since the only
entry of an included $K_0$ was omitted. Descend along A to the
contact, starting as above. Cross the contact and follow B back
to the outlet of $K$, using just the suffix of B from $K$ to the
contact. Complete the set with $I_K(x)$ in place of $I_K(e_K)$.
If A is empty its contribution after $tg$ is simply the outlet
route of $K_0$ to its contact endpoint.

Every included old block contributes one route on each side.
The union therefore has the required pairs and one extra tip $t$.
The specified matchings joined by the described edges leave only
$x$ open. On each blossom side the sole restricted hole is its
designated point. Equation~\eqref{eq:route-h} gives sharpness
also on the descendants.

\begin{lemma}[Uniqueness after merging]\label{lem:merged-routes}
Among matchings admissible for the strict descendants of $H$
in the constructed route for $x$, allowing holes anywhere in the
suffix of $B_H$ starting at $x$ forces precisely the specified
matching with sole hole $x$.
\end{lemma}
\begin{proof}
If $c\ne d$, first remove $tg$, since neither endpoint can be a
hole. For an old active $x$ only one descent is used. In the case
$c=d$, the tip must enter the first block of that descent. Its
entry and internal matching are forced by the entry argument of
Lemma~\ref{lem:head}. At each subsequent step the parent point
precedes $x$, so an allowed hole on the leading outlet would be
later than this parent. All blocks beyond the immediate child have
strictly later parents. Lemma~\ref{lem:head} removes the step
without losing a hole. The final outlet route forces the conclusion
by its own local order.

Now let $x$ be newly active and put $p=p_K$. The number of holes
is odd. All old outlets precede the appended entries, and the
entries are in reverse parent order. Thus holes are confined to
$I_K(x)$ and to entry routes of A with parents at or before $p$.
In particular no entry strictly below $K$ on B can have a hole.

The entries on A with parent strictly before $p$ form an initial
segment. None can contain a hole. Indeed, if $c=d$ and $r\prec p$,
the first block of B is absent and $t$ must enter A. This forces
the first entry of A. At any ordinary step in the segment with
parent $p'\prec p$, points at or before $p'$ have no tight edge
to the entire used portion of B by the parent conditions there.
The same exclusion holds beyond the immediate child on A.
The leading outlet has no original hole. Lemma~\ref{lem:head}
now removes the step, proving the assertion by induction.

If no entry on A has parent $p$, all holes lie in $I_K(x)$.
A singleton or a positive-price blossom entry admits at most one.
Odd parity gives exactly one, excluding any crossing edge of its
matching. The local order forces that hole to be $x$.

The remaining possibility is $c=d$, with $K$ the first block of
B. Each first entry admits at most one hole, so again there is
exactly one in total. If $t$ enters A the hole must be on B and
the preceding argument applies. Suppose instead that $t$ enters
B at $y$ and the hole on A is $z$. Denote the designated entries
of the two blocks by $e_A,e_B$. Then
\[
 e_B\preceq_* y\preceq_* x\prec_* z\preceq_* e_A .
\]
The first inequality follows from the choice of $e_B$.
The edge $ty$ uses the entire crossing allowance on B, so $y$
is the sole restricted hole there. If $x\prec_*y$ the local route
would force $y=x$. The strict middle inequality follows from the
allowed suffix and disjointness. On A the hole $z$ excludes any
crossing, and $e_A\prec_* z$ would likewise force $z=e_A$.
Since the two designated entries are consecutive in the temporary
order, the displayed inequalities imply $x=e_B$ and $z=e_A$.
One of them is the omitted vertex $g$, a contradiction.

We have located the sole hole. Return to the full route with this
information. The side $I_K(x)$ is closed to matching edges from
outside, so its matching is forced and can be removed. For $c=d$
the first entry of B is now absent, either by this removal or by
construction. Thus $t$ and A's first entry are forced. For
$c\ne d$ remove $tg$. The remaining chains start at the outlet
on A and the outlet of $K$ on B. They share no block and have no
holes. Lemma~\ref{lem:twoarms} proves uniqueness on their union.
\end{proof}

\subsection{A witness for every real pair}

The list $B_H$ need not retain either endpoint of a given real
pair. The following stronger invariant will allow the internal
searches to be counted together.

\begin{lemma}[Fixed hole]\label{lem:fixed-hole}
The search operations establish and preserve the following property
whenever they create or retain routes for $H$. For each real pair
$\pi$ in $H$ there is a vertex $v\in\pi$ and a set $P\subseteq H$ containing $\pi$
and $t_H$ such that $P\setminus\{t_H\}$ is a union of pairs,
including the auxiliary pair of every strict descendant met.
With the sole hole prescribed at $v$ there is exactly one
admissible matching relative to the strict descendants, and it
is sharp. The vertex $v$ need not belong to $B_H$.
\end{lemma}
\begin{proof}
We verify the invariant by induction on construction.
A wrapped real pair has the asserted route at its listed vertex.
Transport, expansion and grafting preserve witnesses whenever
they preserve the old routes. For a merge let the old block $K$
containing $\pi$ have the witness $P_K,v$ in its blossom.

If $K$ was forward, use the single descent to $K$ and replace
its last outlet route by $P_K$. The proof forcing successive
entries still works because the parent exclusions apply to
whole blocks. At this stage no restriction of $P_K$ to a suffix
has been used. Once the entry of $K$ has been removed, only
$P_K$ with its prescribed hole remains. Its matching is forced
by induction, even if its blossom has price zero.

If $K$ was reverse, use the construction through the opposite
arm and the contact, with $P_K$ replacing $I_K(x)$. The
positive price of the blossom in $K$ and the prescribed hole
$v$ forbid every crossing of that blossom. Hence $P_K$ is
isolated in the matching and is forced by induction. Remove it.
As in the last paragraph of Lemma~\ref{lem:merged-routes},
the tip's edge and the two remaining chains are forced.
This includes $v=g$ if the omitted entry was real.
In both cases existence and sharpness follow by joining the
specified matchings, using the old witness at $K$. These
witnesses enter only the proof.
\end{proof}

\paragraph{Termination of one search.}
Every growth appends at least one active vertex. Each merge
retains all old active vertices and adds the selectable entries
of at least two blocks with just one deletion. Hence the number
of active vertices strictly increases on each continuing step.
With $m$ available coordinates, $m$ iterations suffice.
In the fixed scan a terminal state is held unchanged and the test
is repeated at readout. Thus the search returns either an
augmenting set with the properties proved above or a forest
admitting neither contact nor growth.
\section{The dual step at a halted search}\label{sec:dual}

Assume $S\ne\varnothing$ at a global site or $q_D>0$ at an internal
one. Suppose neither growth nor contact is possible. For a width
$\delta\ge0$, decrease $a_s$ by $\delta$ for every site root $s$.
For a reached nonroot block with blossom $H$, put $\varepsilon_H=1$
if forward and $-1$ if reverse. Change
\[
       \Delta a_{b_H}=\Delta q_H=\varepsilon_H\delta .
\]
Inside $D$, also decrease $q_D$ by $\delta$, keeping $a_{b_D}$ fixed.
All other values and the matrix stay fixed. Since the single internal
root is $t_D$, this rule preserves every pair equality in~\eqref{eq:dual}.

\begin{lemma}[Limiting width]\label{lem:width}
The ordinary state remains valid exactly when $\delta$ is at most every
entry in the following list. The edge tests use support edges inside
the site.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Condition & Candidate\\
\midrule
Active $u$ and unreached $v$ joined by $uv$ & $\sigma_{uv}$\\
Active $u,v$ in distinct blocks joined by $uv$ & $\sigma_{uv}/2$\\
Reverse block with blossom $H$ & $q_H$\\
Internal site $D$ & $q_D$\\
\bottomrule
\end{tabular}
\end{center}
All entries are strictly positive. At any allowed width the site
blossoms keep their routes.
\end{lemma}
\begin{proof}
For a site vertex $u$ subtract from $\Delta a_u$ the changes in prices
of reached top blossoms containing $u$. The result is
$\lambda_u\delta$ with
\[
 \lambda_u=\begin{cases}
 -1&\text{on an outlet side, including every root},\\
  1&\text{on an entry side},\\
  0&\text{on an unreached block}.
 \end{cases}
\]
In a reached block the interior vertices have coefficient
$-\varepsilon_H$ and the bud has coefficient $\varepsilon_H$.
The enclosing $D$ is excluded from this calculation.

Within one block, slack is unchanged. Indeed, a bud and an interior
vertex gain equal changes to the sum of values and to their distance.
Two interior vertices have unchanged values and distance. Between
different blocks the change is
\[
                 \Delta\sigma_{uv}=(\lambda_u+\lambda_v)\delta ,
\]
because no changing top blossom contains both endpoints. An outlet
vertex having an edge to a different block is active by normality
and the boundary condition. Thus exactly the first two rows of the list
account for negative coefficients, respectively $-1$ and $-2$. A zero
slack there would allow growth or contact. Only the last two rows can
limit price nonnegativity, and both prices are positive by the search
invariants.

If $u\in D$ and $v\notin D$, the price decrease at $D$ supplies
another $\delta$ of slack. Thus
$\Delta\sigma_{uv}=(1+\lambda_u)\delta\ge0$. Edges completely outside
$D$ are unchanged. This accounts for all inequalities and proves
necessity as well as sufficiency. Every site blossom lies in one block.
The matrix, its internal tight adjacency and the prices of its strict
descendants remain fixed, so Lemma~\ref{lem:route-transport} applies.
\end{proof}

Choose the minimum when the list is nonempty. At least one constraint
is met, even if several tie. The forest is then discarded. The lower
bound $L$ in~\eqref{eq:lower} increases by $|S|\delta$ globally and is
unchanged internally.

\begin{proposition}\label{prop:fail}
An empty candidate list certifies that the input is infeasible.
\end{proposition}
\begin{proof}
An internal site always contributes its enclosing price, so the site
is global. Every $\delta>0$ is allowed. If a feasible $G$ existed,
choose $\delta=(c(G)-L+1)/|S|$, positive by~\eqref{eq:lower}.
The new lower bound would be $c(G)+1$, contradicting
Proposition~\ref{prop:lower}.
\end{proof}

This last choice of $\delta$ is only a proof of impossibility. In
particular the algorithm never divides a weight by $|S|$, and the proof
does not need an Archimedean assumption on the ordered field.

\begin{example}[An optimal empty set and an infeasible instance]\label{ex:singleton}
Take $E=\{e\}$, no private indices, both matrices zero and $w_e=1$.
With both twists empty, $P_+=U_1=U_2=E$. The reduction makes
two mandatory roots $r,s$, each joined to its own leaf, say $g,h$.
The leaves form a real pair at unit cost per endpoint. Initially the
only edges have slack one. The two identical width candidates give
$\delta=1$, so $a_r=a_s=-1$ and $L=2$.

In the next search let $r$ grow to $g$. Insertion makes $h$ active
and leaves $sh$ tight since $C_{sg}=0$ in~\eqref{eq:wrap}. The contact
$sh$ joins the two roots. The augmentation of Section~\ref{sec:augment}
selects both leaves at cost two, attaining the bound. Decoding
$Y=E$ gives $X=\varnothing$. If instead only the first twist
contains $e$, there is one mandatory original and one mandatory
dummy. The dummy is isolated. After the sole root-to-leaf edge
becomes tight, growth makes the isolated choice on the other side
active. No edge qualifies for a width candidate and there is no
reverse block. The empty
width list certifies failure, as the two twists now force opposite
choices for $e$.
\end{example}
\section{Augmentation and repair}\label{sec:augment}

A global search has returned an augmenting set $P$. We want to remove
the two roots in $P$ and toggle the real pairs it contains. For each
blossom $H$ met by $P$, the intersection $P\cap H$ consists of $t_H$
and whole pairs. Thus toggling $P$ changes the parity of intersection
with $H$. We first enlarge $P$ so that the pivot preserves this parity
at every positive-price blossom. Two
passes then restore the required zeros in the auxiliary rows. The order
of the splits will also certify the divisions used in these passes.

\subsection{Splitting the crossings}

Call a blossom \emph{used} if it meets $P$. By the search guarantee,
its bud and tip both belong to $P$, and neither belongs to $P$ for an
unused blossom. Every ancestor of a used blossom is used. Discard the
route tables. Scan the labels once in coordinate order, expanding
each unused blossom of price zero when encountered. For each such
blossom $K$, the row $C[t_K,P]$ is zero by the tip condition. Thus the
two-coordinate Schur correction vanishes on $P\times P$. Expansion
preserves the tip condition for all remaining blossoms, so this argument
applies at every step. Distances on $P$ and the intersections of the
remaining blossoms with $P$ are unchanged. Write $C_0,T_0$ for the
resulting matrix and auxiliary set.

The unique tight perfect matching on $P$ is the unique support perfect
matching by the equality case of the cut inequality. In particular
$C_0[P]$ is nonsingular. The algorithm can recover the matching from the
mask of $P$ alone. For distinct $i,j\in P$, the test is
\[
 (C_0)_{ij}\ne 0 \quad\text{and}\quad (C_0*P)_{ij}\ne 0.
\]
Indeed, the second condition is equivalent to nonsingularity on
$P\setminus\{i,j\}$ before the pivot. A support perfect matching there extends
by $ij$ if the first condition holds. Conversely, deleting an edge of
the unique matching leaves a uniquely matched set and hence a
nonsingular minor. Use this pivot only to recover the partners, keeping
$C_0$ for the construction below.

Index the positive-price blossoms $H_1,\ldots,H_r$ by increasing
cardinality, breaking ties by the fixed index order. Every proper
descendant precedes its ancestors, even if their real pairs coincide.
Freeze this order. Process $i=r,\ldots,1$, skipping unused blossoms.

At a used blossom $H=H_i$, let $C,P',N$ denote the current matrix,
enlarged set and matching. Let $xy$ be the unique matching edge with
$x\in H$ and $y\notin H$. The induction below justifies this choice.
Give two fresh indices $\beta,\tau$ the memberships of $b_H,t_H$,
respectively. Thus both enter every proper ancestor of $H$, only
$\tau$ enters $H$, and neither enters any other blossom. Retain all old
entries. For every existing index $z$, including earlier copies, put
\[
 C_{\beta z}=\begin{cases}C_{xz}&z\notin H,\\0&z\in H,\end{cases}
 \qquad
 C_{\tau z}=\begin{cases}C_{yz}&z\in H,\\0&z\notin H,\end{cases}
 \qquad C_{\beta\tau}=0.
\]
Complete the matrix by alternation. Set
$a_\beta=a_x-Q_{x\beta}$ and $a_\tau=a_y-Q_{y\tau}$.
Adjoin $\beta,\tau$ to $P'$ and replace $xy$ by $x\tau,\beta y$ in
$N$ (Figure~\ref{fig:split}). Old buds and tips stay in place during all splits.
For the temporary indices we require only the edge inequalities.
Their pair equalities and the restrictions on their incident edges
will be established after the pivot.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,thick,
 vtx/.style={circle,draw=ink,fill=white,inner sep=1pt,minimum size=5.5mm},
 newv/.style={vtx,fill=teal!11,draw=teal}]
 \begin{scope}
 \draw[fill=ink!3,draw=ink!40,rounded corners=7pt] (0,0) rectangle (2.45,1.9);
 \node[text=ink] at (.45,1.53) {$H$};
 \draw[ink,line width=1.1pt](1.3,.9)--(3.65,.9);
 \node[vtx] at (1.3,.9) {$x$};
 \node[vtx] at (3.65,.9) {$y$};
 \node[font=\small] at (2.4,-.4) {One crossing};
 \end{scope}
 \draw[->,ink!75] (4.68,.9)--node[above,font=\small]{split}(5.87,.9);
 \begin{scope}[xshift=6.25cm]
 \draw[fill=ink!3,draw=ink!40,rounded corners=7pt] (0,0) rectangle (2.87,1.9);
 \node[text=ink] at (.43,1.53) {$\widehat H$};
 \draw[teal,line width=1.1pt](.78,.9)--(2.10,.9);
 \draw[teal,line width=1.1pt](3.63,.9)--(4.95,.9);
 \node[vtx] at (.78,.9) {$x$};
 \node[newv] at (2.10,.9) {$\tau$};
 \node[newv] at (3.63,.9) {$\beta$};
 \node[vtx] at (4.95,.9) {$y$};
 \node[font=\small] at (2.85,-.4) {No crossing};
 \end{scope}
\end{tikzpicture}
\caption{Splitting an edge at a positive-price blossom. Shading marks the
interior. Only matching edges are drawn. The entry $C_{xy}$ stays in
the matrix. The two new vertices copy opposite endpoints on their
respective sides, and their values sum to $-q_H$.}
\label{fig:split}
\end{figure}

\begin{lemma}\label{lem:augsplit}
Each split is defined and preserves the edge inequalities. At every
stage the current enlarged set has a unique support perfect matching,
which is tight. Its principal submatrix is nonsingular.
\end{lemma}
\begin{proof}
Initially the prescribed matching crosses each used blossom once
and each unused blossom zero times. At a split the new membership
patterns and laminarity give
\begin{align*}
 Q_{xz}&=Q_{x\beta}+Q_{\beta z} &&(z\notin H),\\
 Q_{yz}&=Q_{y\tau}+Q_{\tau z} &&(z\in H),\\
 Q_{x\beta}+Q_{y\tau}&=Q_{xy}+q_H.
\end{align*}
For the first identity, the cuts separating $x$ from $\beta$ are $H$
and the proper descendants containing $x$. The remaining cuts
separating $x$ from $z$ separate $\beta$ from $z$. For the second,
the cuts between $\tau$ and $z$ are exactly the proper descendants
containing $z$. In the last sum $H$ is counted twice and every other
cut separating $x,y$ once. Thus each copied nonzero entry inherits
its original slack, and tightness of $xy$ gives
$a_\beta+a_\tau=-q_H$. In particular the replacement edges are
nonzero and tight.

The crossing count drops from one to zero at $H$. At each proper
ancestor and each disjoint blossom, $x,\beta,\tau$ have identical
membership. At each proper descendant, $y,\beta,\tau$ have identical
membership. Hence all other crossing counts are unchanged. This proves
inductively that each required crossing exists, even if several splits
trace back to the same initial edge.

For uniqueness let $A=P'\cap H$ and $B=P'\setminus H$ just before the
split. Removing $xy$ leaves matchings on $A\setminus\{x\}$ and
$B\setminus\{y\}$. Since the new matching is tight, every support
perfect matching on the enlarged set is tight by the cut inequality.
The set $A\cup\{\tau\}$ is even and $q_H>0$, so the number of crossings
is even and at most one. It is zero. Relabeling $\tau$ as $y$ in the
inside matching and adjoining the old matching on $B\setminus\{y\}$
gives a perfect matching before the split. Inductive uniqueness forces
the inside matching. Relabeling $\beta$ as $x$ and adjoining the old
matching on $A\setminus\{x\}$ forces the outside one. Nonsingularity
follows from uniqueness on the support.
\end{proof}

Write $\widehat C,\widehat a,\widehat H,P^*$ for the matrix, values,
extended blossoms and enlarged set after the last split.

\begin{lemma}\label{lem:augparts}
If $I$ is the set of endpoints of any subcollection of the final
matching edges, then
\[
 \widehat a(I)=0,\qquad
 |I\cap\widehat H|\equiv0\pmod 2\quad(q_H>0),\qquad
 \det\widehat C[I]\ne0.
\]
\end{lemma}
\begin{proof}
Each edge stays on one side of every positive-price cut. Its distance
and hence its sum of endpoint values are zero. A second matching on
$I$ would extend by the remaining edges to a second matching on $P^*$.
This also proves the claim for the empty and full subcollections.
\end{proof}

\subsection{The pivot and the surviving coordinates}

Write $R=P\cap S$, $L_V=P\cap V$ and $W_0=R\sqcup L_V$. Split $T_0$
into the old pairs $T_{\rm use}$ of used blossoms and $T_{\rm keep}$
of unused blossoms. Let $T_{\rm new}$ consist of all copied pairs.
Compute
\[
 B=\widehat C*P^*,\qquad
 a'_v=\begin{cases}
 -\widehat a_v&v\in P^*,\\
 \widehat a_v&v\notin P^*.
 \end{cases}
\]
Delete $R\sqcup T_{\rm use}$ from $B$ to obtain $B_0$. Set
$S'=S\setminus R$, $F'=F\triangle L_V$ and
$T'=T_{\rm keep}\sqcup T_{\rm new}$. The identities
\[
 P^*=W_0\sqcup T_{\rm use}\sqcup T_{\rm new},
 \qquad P^*\triangle T'=W_0\sqcup T_0
\]
will account for both the toggle and the auxiliary indices.

Discard all zero-price blossoms. For each survivor $H_i$ use the new
pair $U_i=\{b_i,t_i\}$ if it was split and its original pair otherwise.
Here $b_i,t_i$ name the surviving bud and tip. Restrict $\widehat H_i$
to the retained indices to obtain $H_i'$. Each $H_i'$ contains its
tip, its original real pairs and exactly the auxiliary pairs of its
surviving proper descendants. The tip of each ancestor still lies
outside its proper descendants. In particular
$U_\ell\cap H_k'=\varnothing$ whenever $k<\ell$.

For any set $X$ of retained indices,
\[
 a'(X)=\widehat a(P^*\triangle X)-\widehat a(P^*)
       =\widehat a(P^*\triangle X).
\]
By Lemma~\ref{lem:augparts}, $X$ and $P^*\triangle X$ also give the same
parity at each positive-price cut, using $H_i'$ and $\widehat H_i$,
respectively. For an edge $uv$ of $B_0$, the minor on $\{u,v\}$ is
nonsingular, so $\widehat C[P^*\triangle\{u,v\}]$ is nonsingular.
The cut inequality gives $a'_u+a'_v\ge Q_{uv}$ in the retained
system. Each split pair now has value sum $q_{H_i}$, and each
unchanged auxiliary pair keeps that sum. For each real pair toggled in
$F$ we negate both endpoint values, leaving the other pairs unchanged. Thus all pair equalities
hold. The old and new auxiliary contributions on $P^*$ cancel pairwise,
with zero contribution from used zero-price blossoms. Consequently
\[
 0=\widehat a(P^*)=a(R)+c(F')-c(F),\qquad
 c(F')-a'(S')=c(F)-a(S).
\]

For every $Z\subseteq S'\sqcup V$ the principal pivot identity yields
\begin{align*}
 \det B_0[T'\cup Z]\ne0
 &\iff \det\widehat C[P^*\triangle(T'\cup Z)]\ne0\\
 &\iff \det C_0[T_0\cup(W_0\triangle Z)]\ne0\\
 &\iff \det M[\bigl((S_0\setminus S')\cup F'\bigr)\triangle Z]\ne0 .
\end{align*}
The middle step uses that splitting never changes entries on old
indices. The last uses the old representation and
$((S_0\setminus S)\cup F)\triangle W_0=(S_0\setminus S')\cup F'$.
This proves the representation for all principal tests before repair.

\begin{lemma}\label{lem:augprefix}
For $J_j=\bigsqcup_{i=1}^j U_i$ and every $0\le j\le r$,
$B_0[J_j]$ is nonsingular.
\end{lemma}
\begin{proof}
Let $\mathcal I$ be the set of indices of the used positive-price
blossoms. Immediately after processing $r,\ldots,j+1$ the enlarged
set was
\[
 P_j=P\sqcup\bigsqcup_{\substack{i>j\\ i\in\mathcal I}}U_i,
 \qquad
 P^*\triangle J_j=P_j\sqcup
 \bigsqcup_{\substack{i\le j\\ i\notin\mathcal I}}U_i .
\]
By Lemma~\ref{lem:augsplit}, $\widehat C[P_j]$ is nonsingular, since
later splits preserve its entries. For an unused blossom $K$, the
tip row on the initial set $P$ is zero. It stays zero on the growing
set because each new entry in this row is either zero or copied,
up to sign, from the same row at a point of the current set.
The entry at $b_K$ stays nonzero.

Now remove the unused pairs on the right in increasing order of index.
At $U_i$ every remaining such pair is outside $H_i$, so $t_i$ is
adjacent only to $b_i$ in the current minor. Leaf elimination gives
\[
 \det\widehat C[P^*\triangle J_j]
 =\det\widehat C[P_j]\!
   \prod_{\substack{i\le j\\ i\notin\mathcal I}}
      \widehat C_{b_it_i}^{\,2}\ne0.
\]
The pivot identity applies because $J_j$ contains no deleted index.
\end{proof}

\subsection{Two passes of congruence operations}

Starting with $C=B_0$, hold memberships, prices and values fixed,
writing $a$ for $a'$. To clear row $w$ on a target set $E_0$ avoiding
$w,y$, take $C_{wy}\ne0$ and let
\[
 \lambda_x=\begin{cases}
 -C_{wx}/C_{wy}&x\in E_0,\\
 0&x\notin E_0.
 \end{cases}
 \qquad
 C'_{uv}=C_{uv}+\lambda_u C_{yv}+\lambda_v C_{uy}.
\]
This is the congruence $e_x\mapsto e_x+\lambda_xe_y$ on each target.
The quadratic term vanishes since $C_{yy}=0$. These operations commute
because $e_y$ is fixed. The row of $y$ stays unchanged, as does every
row $z$ satisfying $\lambda_z=0$ and $C_{zy}=0$.

\begin{proposition}\label{prop:augrepair}
The following two passes are defined and restore the ordinary state
with only positive-price blossoms. The lower bound is unchanged and
the number of unprocessed mandatory indices decreases by two.
\end{proposition}
\begin{proof}
In increasing order $i=1,\ldots,r$, take
$w=t_i$, $y=b_i$ and $E_0=\overline{H_i'}\setminus\{b_i\}$, with
the complement in the retained set. At the start of step $i$, all
earlier tips are clear outside their own blossoms except at their
buds, with nonzero bud entries. All $C[J_j]$ for $j\ge i$ are
nonsingular, initially by Lemma~\ref{lem:augprefix}. Peel the earlier
pairs from $C[J_i]$ in increasing order. Each tip is a leaf when
removed since all higher-index pairs lie outside its blossom. Hence
\[
 0\ne\det C[J_i]
 =\left(\prod_{k<i} C_{b_kt_k}^{\,2}\right) C_{b_it_i}^{\,2}.
\]
This proves that the next division is valid. The step clears $t_i$
while retaining its entry at $b_i$. For $k<i$ we have
$C_{t_kt_i}=C_{t_kb_i}=0$, so $\lambda_{t_k}=0$ and the entire row
of $t_k$ stays fixed. For $j>i$, $b_i\in J_j$ makes the operation
on $C[J_j]$ an invertible congruence. This closes the induction.

In decreasing order $i=r,\ldots,1$, take $w=b_i$, $y=t_i$ and
$E_0=H_i'\setminus\{t_i\}$. The tip row of $t_i$ is fixed. Every
$z\notin H_i'$ other than $b_i$ has $\lambda_z=0$ and $C_{zt_i}=0$,
so its row stays fixed. This includes all buds already treated in
this pass and all other tips except those of proper descendants.
For each descendant $H_k'$ the tip condition gives
$C_{t_kb_i}=C_{t_kt_i}=0$, so its tip row also stays fixed. Thus all
bud--tip entries stay nonzero, and every bud is cleared inside its
blossom except at its tip.

In both passes the source $y$ is in $T'$, so each principal test
containing $T'$ undergoes an invertible congruence. For a nonzero
coefficient $\lambda_x$, the edge $wx$ is present and $x$ is on the
same side of $H_i'$ as $y$. The only blossom separating $w,y$ is
$H_i'$. Hence
\begin{equation}\label{eq:repairbound}
 a_x-a_y=(a_x+a_w)-(a_y+a_w)
 \ge Q_{wx}-q_{H_i}=Q_{xy}.
\end{equation}
A newly nonzero entry $xz$ created by adding $y$ to $x$ requires a
previously nonzero entry $yz$. Thus
$a_x+a_z\ge Q_{xy}+Q_{yz}\ge Q_{xz}$. This argument applies to each
individual addition since the pivot entry and the unprocessed entries
of row $w$ stay fixed. It proves the edge inequalities throughout.
All pair equalities and the lower bound remain unchanged. Finally,
$|S'|=|S|-2$ by the search guarantee. If $r=0$ both passes are empty.
\end{proof}

\section{A weight-independent search bound}
\label{sec:progress}

A dual step can make an edge tight and the next search can eliminate
that edge by a graft. Thus counting newly tight edges would require
a persistence property that we do not have. Following the use of
blossom orientations in weighted linear matroid parity~\cite{IK},
we count progress at the ends of searches. A nonsingular principal
submatrix certifies the information that survives a change of forest.
We then analyze the matrix entries only when the count fails to
increase.

\subsection{Intervals and the supply of blossom labels}

A global interval starts with $S\ne\varnothing$ and ends with an
augmentation or a proof of infeasibility. An internal interval processes
one old blossom $D$ until $q_D=0$. Use $S_*,V_*,\mathcal H$ for the
roots, real vertices and blossoms of the current search. Globally they
are $S,V$ and all live blossoms. Inside $D$ they are $\{t_D\}$,
$V\cap D$ and the strict descendants of $D$. Write
\[
 T_*=\bigcup_{H\in\mathcal H}\{b_H,t_H\}.
\]
The roots, real pairs, $F$ and the values of real vertices stay fixed
throughout an interval. The sets $\mathcal H$ and $T_*$ are evaluated
in the current state.

We first justify using a fixed set of labels, even on a finite prefix
of an interval whose termination is still to be proved. The real
support of $H$ is $V\cap H$. Every strict descendant of an
equipped blossom has strictly smaller real support. Wrapping a real pair
creates a blossom supported on that pair, and a merge joins at least two
disjoint nonempty supports. Grafting retains the support, and expanding
a blossom preserves the supports and inclusions of the survivors.
The same strict inclusions hold immediately after repair, since the
surviving blossoms have retained their real vertices and their nesting.

On a set of $r>0$ vertices a laminar family of distinct nonempty
subsets has at most $2r-1$ members. Indeed, add the whole set and
the singletons, and form the inclusion tree. Each internal node has
at least two children, so there are at most $r-1$ internal nodes.
For $r=0$ the family is empty. The support sets here are distinct
within a family with strict inclusions, since incomparable blossoms
are disjoint.

For rebuilding, the following count uses the preservation of equipped
new blossoms in Lemma~\ref{lem:internal-coverage}. That lemma is an
induction on finite prefixes and does not assume termination.
During rebuilding, an old blossom and a newly created one can have
equal real support. The old labels still pending form a subset of the
labels present just after repair and number at most $2|V|$.
The new equipped blossoms also number at most $2|V|$ by the
same tree bound. Thus at the start of a search there are at most
$4|V|$ labels outside its family. During that search the outside
labels stay fixed and the current family has at most $2|V_*|$
members. The reserved $6|V|+1=12(n+x+y)+1$ bud positions therefore
always leave a free position for insertion. Each has a distinct tip
position. The separate copies used during augmentation never compete
for these positions. In what follows $m=52n+50(x+y)+5$ counts all
positions in the representation, including the copies.

A \emph{stop} is a forest admitting neither contact nor growth, just
before a positive dual step of minimum limiting width. A search with
no limiting width ends the global interval by infeasibility and is
counted separately. Write $A\to B$ for successive stops at the same
site. From $A$ we take the dual step, discard the forest, expand
zero-price top blossoms until no such blossom remains,
and search again from the roots. In an internal interval the step
at $A$ must leave $q_D>0$ for $B$ to occur. All arguments below
apply to arbitrary finite sequences of such stops.

\subsection{Witnesses for active vertices}

Let $s\in S_*$, let $G\subseteq V_*$ be a union of real pairs,
and take $v\in G\cup T_*$. Define
\begin{align*}
 X(s,G,v)&=(\{s\}\cup G\cup T_*)\setminus\{v\},\\
 f(s,G,v)&=a_s+a(G)-a_v+
                  \sum_{\substack{H\in\mathcal H\\v\in H}}q_H .
\end{align*}
Before deletion of $v$, the intersection with each $H\in\mathcal H$
consists of its tip and complete pairs. Hence $X=X(s,G,v)$ meets
$H$ oddly exactly when $v\notin H$. Blossoms outside $\mathcal H$
contain either all or none of the even set $X$. As
$a(T_*)=\sum_{H\in\mathcal H}q_H$, the matching inequality~\eqref{eq:tax} gives
\begin{equation}
 \det C[X]\ne0
 \quad\Longrightarrow\quad
 f(s,G,v)=a(X)-\tau(X)\ge 0 .
 \label{eq:progress-gap}
\end{equation}
Call $(s,G)$ a \emph{witness} for $v$ if $C[X]$ is nonsingular and
$f(s,G,v)=0$. Witnesses are used in the proof alone.

\begin{lemma}\label{lem:progress-witness}
Every active vertex other than a root has a witness.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:rootchain} to the chain from the root $s$
to the block of $v$. Its vertex set $U$ consists of $s$, a union
$G$ of real pairs and the auxiliary pairs of precisely the site
blossoms met by $U$. The chain gives a matching with the sole hole
$v$. Deleting $v$ leaves a tight perfect matching on
$U\setminus\{v\}$.

To check uniqueness, take any tight perfect matching on this last
set. For each positive-price site blossom containing $v$, the
intersection with $U\setminus\{v\}$ is even. Its crossing count is
even and at most one, hence zero. Restoring the hole $v$ therefore
respects the bound of one on crossings plus holes at every
positive-price site blossom. The uniqueness assertion for the chain
forces the entire matching. It follows that the corresponding
principal matrix is nonsingular by Lemma~\ref{lem:support}, since
the matching inequality is an equality and every support perfect
matching must be tight.

Now include the auxiliary pairs of all unused site blossoms. For an
inclusion-minimal unused blossom the only vertex of its interior
still present among these added pairs is its tip, which can match
only its bud. Removing this pair and continuing from the inside out
forces all the added edges. Each is tight and crosses only its own
blossom. Thus the enlarged set, exactly $X(s,G,v)$, also has a unique
tight perfect matching. This proves both assertions in the definition.
\end{proof}

\begin{lemma}\label{lem:progress-transfer}
At a stop every vertex with a witness lies on an outlet side.
The witness survives the dual step. It also survives a sequence
of expansions, insertions, reverse growths and grafts provided $v$
is never deleted and no graft uses $v$ as its bud.
\end{lemma}
\begin{proof}
The matrix and the test set stay fixed during the dual step. For
a positive admissible width $\delta$ the root contributes $-\delta$
to the change of $f$, and $a(G)$ stays fixed. The dual update gives
\[
 \Delta f(s,G,v)=
 \begin{cases}
 0 & \text{on an outlet side},\\
 -2\delta & \text{on an entry side},\\
 -\delta & \text{in an unreached block}.
 \end{cases}
\]
For an internal search the summation defining $f$ excludes $D$.
Since $f$ starts at zero, \eqref{eq:progress-gap} forces the first
case. Membership in the outlet side alone need not imply membership
in its ordered set of active vertices.

On insertion of a zero-price blossom, the test set gains both
auxiliary vertices. Pivoting on these two positions recovers the old
principal test, so nonsingularity is equivalent before and after.
Expansion uses the converse equivalence. Neither operation changes
$f$. A graft is a simultaneous row and column shear using its bud
$b_H$. When $v\ne b_H$, the test set contains $b_H$, so restriction
to the test set is itself an invertible congruence. Prices and vertex
values stay fixed. Reverse growth makes no change to the matrix or
the dual variables. Induction proves the assertion, with $T_*$
recomputed after each operation.
\end{proof}

\subsection{A monotone integer potential}

At a stop $A$ assign each site blossom $H$ a score
\[
 s_A(H)=
 \begin{cases}
  1 & \text{if $H$ is a forward top blossom or lies inside one},\\
 -1 & \text{if $H$ itself is a reverse top blossom},\\
 -2 & \text{otherwise}.
 \end{cases}
\]
Set $\Phi(A)=\sum_{H\in\mathcal H}s_A(H)$. Give unused positions and positions outside the site score zero.
Thus $-2m\le\Phi(A)\le m$. We call $A\to B$ a \emph{tie} when
$\Phi(A)=\Phi(B)$.

\begin{lemma}\label{lem:progress-monotone}
For $A\to B$ one has $\Phi(A)\le\Phi(B)$. In a tie there is
no expansion, wrapping of a real pair or merge. The blocks,
their reached status, their orientations and the sets of active
vertices in them agree at the two stops.
\end{lemma}
\begin{proof}
Compare the labels at both stops through the intermediate family
left after zero-price expansions. A label removed in this phase
and a new label assigned to the same position count as a deletion
and an insertion.

A forward top blossom $H$ has positive price after the step.
Neither it nor its descendants can be expanded. Its ordered set
$B_H$ contains a real active vertex. By
Lemmas~\ref{lem:progress-witness} and~\ref{lem:progress-transfer}
this vertex lies on an outlet side at $B$. If $H$ stays maximal,
the presence of this vertex inside $H$ forces the forward orientation.
If a merge absorbs $H$, the enclosing block is forward and every
subsequent merge keeps it inside a forward block. Thus all labels
of score $1$ retain that score.

A reverse top blossom that survives expansion either undergoes
a forward graft, is absorbed in a merge, or remains maximal without
such a change. In the first two cases it ends with score $1$.
In the last case its old active bud keeps its witness, as no graft
uses that bud. An outlet at the bud forces the reverse orientation.
All other surviving labels start at $-2$, the least possible score.
Every deleted label consequently had negative score. Every new label
starts in a forward block and ends in one, possibly as a descendant.
These comparisons prove monotonicity position by position, including
positions used twice.

Equality precludes every deletion, insertion and strict score increase.
Only growth into existing top blossoms can occur. Their scores
distinguish the three possibilities of forward, reverse and unreached.
The ordered sets $B_H$ are unchanged by these growths. Together with
the roots and the reverse buds they determine the same active sets
at the two stops. The parent choices and the order across blocks
may still differ.
\end{proof}

\subsection{Why two successive ties are impossible}

For a forward top blossom $H$ write $p_H$ for the active parent
point of the block $H\cup\{b_H\}$. Call a stop \emph{cleared} if
\[
                  C[p_H,H]=0
       \qquad\text{for every forward top blossom }H .
\]
The second stop of a tie is cleared. Indeed, the search producing
it uses only growth into existing blocks. A forward graft clears
the whole parent row on $H$ by \eqref{eq:graft-cross}. Later grafts
act on disjoint unreached blocks and leave both that row's index
and $H$ outside their target. Reverse growth leaves the matrix fixed.

\begin{lemma}\label{lem:progress-advance}
If $A\to B\to E$, then $\Phi(A)<\Phi(E)$.
\end{lemma}
\begin{proof}
It suffices to prove that a tie cannot start at a cleared stop.
Suppose $B\to E$ is a tie and $B$ is cleared. All block names,
orientations and parent vertices below refer to $B$ unless explicitly
specified. Let $B^+$ denote the state just after its dual step.
From $B^+$ to $E$ the dual data are fixed and all changes to $C$
are grafts at distinct forward top blossoms.

Consider such a graft on $H$ with bud $b=b_H$ and actual parent $r$
in the new search. Write $C$ for the matrix just before this graft.
For $i\notin H$, $j\in H$ the update and the distance identity give
\begin{align*}
 C'_{ij}&=C_{ij}-C_{ib}C_{rj}/C_{rb},\\
 \sigma_{ij}&=\sigma_{ib}+\sigma_{rj}.
\end{align*}
Indeed, $Q_{ij}=Q_{ib}+Q_{bj}$ and $Q_{rj}=Q_{rb}+Q_{bj}$,
and $rb$ is tight. A change of tight adjacency requires
$\sigma_{ij}=0$ and both numerator factors nonzero. Their slacks
are then nonnegative and sum to zero, so both factors are tight
edges. Tight adjacency within $H$ is preserved by Lemma~\ref{lem:graft},
and outside $H$ the entries do not change.

Start with an empty set $Z$. At the graft on $H$ put into $Z$
every $j\in H$ for which $rj$ is tight immediately before the graft.
No vertex outside the forward blossoms can enter $Z$. We claim that
after every prefix of grafts the following two assertions hold.
\begin{enumerate}
 \item For any two vertices outside $Z$, tight adjacency agrees with
 its value at $B^+$.
 \item For each forward $H$, if $j\in H\cap Z$ and $p_H\notin Z$,
 then $p_Hj$ is tight.
\end{enumerate}
The first assertion follows directly from the preceding calculation.
For the second, consider the instant $j$ enters $Z$. Before this
graft both $j$ and the bud $b$ lie outside $Z$ by disjointness.
The old parent edge $p_Hb$ is tight at $B^+$, since its endpoints
are an outlet and an entry in distinct blocks. If $p_H$ is
still outside $Z$, the first assertion preserves this edge. It also
shows that $p_Hj$ was not tight immediately before the graft,
since its entry was zero at $B^+$. But
$\sigma_{p_Hj}=\sigma_{p_Hb}+\sigma_{rj}=0$, so the entry just
before the graft must itself be zero. The update gives
\[
             C'_{p_Hj}=-C_{p_Hb}C_{rj}/C_{rb}\ne0 .
\]
This proves the second assertion for a new member. For an earlier
member $j$, a later graft on a different block can alter this
adjacency only if it adds $p_H$ to $Z$, by the same calculation.
This completes the induction.

If any active vertex of $B$ belongs to the final $Z$, choose the
earliest such $j$ in the active order of $B$. It lies in a forward
blossom $H$, whose old parent $p_H$ is earlier and active. Hence
$p_H\notin Z$. The second assertion now gives a tight edge between
active vertices in distinct blocks at $E$, a forbidden contact.
Thus every old active vertex stays outside $Z$, as does every vertex
of an unreached block.

The limiting width at $B$ cannot be the price of a reverse top
blossom, since that would force expansion. Nor can it be $q_D$
in an internal search, since that would end the interval. Some edge
therefore attains the limiting width. It joins an active vertex to an
unreached block or joins active vertices of different blocks. It is
tight at $B^+$ and remains tight at $E$ by the first assertion.
Growth or contact is possible at $E$, a contradiction. Thus a tie
ends at a cleared stop and cannot start at one. Monotonicity proves
the strict inequality.
\end{proof}

\subsection{The bound for one interval}

\begin{proposition}\label{prop:progress-rounds}
A global interval takes at most $6m+3$ searches, including its final
decision. At a fixed internal site there are at most $6m+2$
positive dual steps.
\end{proposition}
\begin{proof}
For a nonempty finite prefix of stops $A_1,\ldots,A_s$, set $\epsilon_1=0$
and let $\epsilon_i$ for $i>1$ indicate a tie in the preceding
transition. The integer
\[
          \rho_i=2\bigl(m-\Phi(A_i)\bigr)+1-\epsilon_i
\]
lies between $0$ and $6m+1$. A strict increase of $\Phi$ lowers
$\rho$ by at least one. In a tie, Lemma~\ref{lem:progress-advance}
forces $\epsilon_i=0$ and $\epsilon_{i+1}=1$, again lowering
$\rho$. Hence $s\le6m+2$. A global interval can require one more
search to augment or decide infeasibility. At an internal site there
is only one root, and $q_D$ always supplies a finite width while
positive. The final dual step there brings $q_D$ to zero.
\end{proof}

Every search is finite, so the bound on all finite prefixes proves
termination of each interval. After an augmentation the finite set
of pending old blossoms loses one member per completed internal
interval. The next global interval has two fewer roots. This proves
termination independently of the magnitude or spacing of weights.
A bound on the \emph{total} number of internal searches after an
augmentation requires the additional argument below.
\section{Rebuilding the routes after augmentation}\label{sec:internal}

The two repair passes restore the matrix conditions. A route through
a blossom, however, depends on the tight graph before the pivot.
We discard all such routes. Following the idea of searching inside
blossoms in weighted linear matroid parity~\cite{IK}, we remove the
surviving blossoms from the inside out, using a single root at a time.
Bounding each search interval separately would allow a quadratic
number of searches per augmentation. We prove a linear bound by
tracking one endpoint of every real pair in each surviving blossom.

\subsection{Internal witnesses}

Following the predicate \texttt{Dual.Paid}, call a set $X$ \emph{paid}
if $C[X]$ is nonsingular and
$a(X)=\tau(X)$, with the tax of~\eqref{eq:tax}. For a real pair
$\pi\subseteq H$, an \emph{internal witness} consists of a union $G$
of real pairs in $H$ containing $\pi$ and an endpoint $v\in\pi$ for which
\begin{equation}\label{eq:internal-test}
 X_H=(T\cap H)\sqcup(G\setminus\{v\})\qquad\text{is paid}.
\end{equation}
Here $T\cap H$ consists of $t_H$ and the auxiliary pairs of all strict
descendants of $H$. Thus this is precisely the test $X(t_H,G,v)$
at the internal site $H$. The witness need not designate an active
vertex. It is used only in the proof.

\begin{lemma}\label{lem:internal-completion}
Every equipped blossom in an ordinary state has an internal witness
for each of its real pairs.
\end{lemma}
\begin{proof}
Fix $\pi$ and take a set $P$ and a hole $v$ from
Lemma~\ref{lem:fixed-hole}. Put $G=P\cap V$. Let $\mathcal J$ consist
of the strict descendants of $H$ disjoint from $P$. Since $P$ contains
the auxiliary pair of each descendant it meets and cannot contain
a bud without its tip,
\[
 X_H=(P\setminus\{v\})\ \sqcup\
       \bigsqcup_{J\in\mathcal J}\{b_J,t_J\}.
\]
Every descendant of a member of $\mathcal J$ also belongs to
$\mathcal J$. Process these blossoms from the inside out. At the
turn of $J$, the only remaining vertex in $J$ is $t_J$, which
forces the edge $t_Jb_J$ by~\eqref{eq:normal}. This edge is tight
and crosses only the cut of $J$.

Consequently the matching in the fixed-hole lemma extends to a tight
perfect matching on $X_H$. Conversely, remove the forced edges from
any tight perfect matching on $X_H$. For each positive-price strict
descendant $K$ containing $v$, the intersection $X_H\cap K$ is even.
Indeed, before removing $v$ the intersection consists of $t_K$ and
whole pairs. The matching crosses $K$ an even number of times and
at most once, hence never. Restoring the hole at $v$ therefore respects
the bound of one on holes plus crossings. For all other positive-price
descendants the hole contributes zero. There are no crossings of $H$
or any ancestor. The two constructions are inverse, so there is exactly
one tight perfect matching. Equality in~\eqref{eq:tax} follows, and
every support perfect matching is tight by the same equality.
Lemma~\ref{lem:support} now gives nonsingularity.
\end{proof}

\subsection{Transport through the pivot and repair}

\begin{lemma}\label{lem:internal-shift}
Every positive-price blossom $H$ before augmentation retains an
internal witness for each real pair after the large pivot and deletion,
before either repair pass.
\end{lemma}
\begin{proof}
Fix $G,v$ as in Lemma~\ref{lem:internal-completion}. First consider the
preliminary expansion of an unused zero-price blossom $K$. If
$K\subsetneq H$, its auxiliary pair $E_K=\{b_K,t_K\}$ lies in $X_H$,
and
\[
 \det C[X_H]=C_{b_Kt_K}^{\,2}\det(C/E_K)[X_H\setminus E_K].
\]
The removed pair has value zero and meets each surviving blossom in
zero or two vertices. If $K$ is an ancestor or disjoint, the expansion
leaves entries on $H$ unchanged because all vertices of $H$ are on
the same side of $K$ and outside $E_K$. In either case the disappearing
price is zero. This proves preservation throughout the preliminary
expansions.

Write $X$ for the resulting test and hold its indices fixed during
subdivision. Denote the extended cut by $\widehat H$. The enlarged
matrix $\widehat C$ agrees with the old matrix on old indices.
Values, prices and memberships of those indices are unchanged, so $X$
is still paid and lies in $\widehat H$. Split the final pivot set into
\[
 Y=P^*\cap\widehat H,\qquad Z=P^*\setminus\widehat H.
\]
Each part is a union of edges of the designated matching, since this
matching crosses no positive-price cut. By Lemma~\ref{lem:augparts}
both parts have value zero and even intersection with every
positive-price cut, and $\widehat C[Z]$ is nonsingular.

We claim that $X\sqcup Z$ is paid. Adding $Z$ preserves both the value
and the tax, so equality holds. Every support perfect matching on the
union is therefore tight. Its number of crossings of $\widehat H$ is
even because $|X|$ is even, and is at most one because $q_H>0$.
No such matching uses a cross edge. Zeroing the cross entries thus
preserves the determinant by Lemma~\ref{lem:support}, giving
\[
 \det\widehat C[X\sqcup Z]
   =\det\widehat C[X]\det\widehat C[Z]\ne0 .
\]
This argument allows nonzero cross entries and multiple perfect
matchings on $X$.

Put $X'=X\triangle Y$. Then $P^*\triangle X'=X\sqcup Z$, even
if $X$ and $Y$ overlap. The principal pivot identity proves that
$B[X']$ is nonsingular. The sign change gives
\[
 a'(X')=\widehat a(X\sqcup Z)-\widehat a(P^*)=\widehat a(X).
\]
The parity of the intersection with every positive-price cut is
unchanged by toggling $Y$. The zero-price cuts can be forgotten in
this calculation.

It remains to check the indices. Put $L_H=Y\cap V$, a union of real
pairs. The new real part is $G'\setminus\{v'\}$, where
\[
 G'=(G\triangle L_H)\cup\pi,\qquad
 v'=\begin{cases}
       \bar v & \pi\subseteq L_H,\\
       v & \pi\cap L_H=\varnothing .
     \end{cases}
\]
Indeed, toggling both ends of $\pi$ exchanges the missing endpoint.
Neither $X$ nor $Y$ contains a mandatory vertex. For the auxiliary
indices the use of the extended cut gives
\begin{align*}
 X\setminus V&=\widehat H\cap(T_{\rm use}\sqcup T_{\rm keep}),\\
 Y\setminus V&=\widehat H\cap(T_{\rm use}\sqcup T_{\rm new}),\\
 X'\setminus V&=\widehat H\cap(T_{\rm keep}\sqcup T_{\rm new})
               =H'\cap T'.
\end{align*}
For the pair of $H$ itself, only the tip of each version belongs
to $\widehat H$. Thus $X'$ avoids all deleted coordinates and
$B_0[X']=B[X']$. After renaming the retained copies the test has
exactly the form~\eqref{eq:internal-test}.
The value and parity identities above prove the claim.
\end{proof}

\begin{lemma}\label{lem:internal-repair}
Both repair passes preserve all these internal witnesses with their
indices fixed.
\end{lemma}
\begin{proof}
Fix one test $X=X_H$ immediately before a repair shear with source
$y$ and coefficients $\lambda_x$. The source is auxiliary. If it
belongs to $X$, the shear restricts to an invertible congruence on
$X$. Otherwise $y\notin H$, since $X$ contains every auxiliary
index of $H$. Consider any $x\in X$ with $\lambda_x\ne0$.
By~\eqref{eq:repairbound} we have $a_x-a_y\ge Q_{xy}$. Write
$X''=(X\setminus\{x\})\cup\{y\}$ and let $e$ be the sum of the
prices of cuts separating $x,y$ whose intersection with $X$ is even.
The cut of $H$ contributes, so $e\ge q_H>0$. Exactly the separating
cuts change parity. It follows that
\[
 \tau(X'')-\tau(X)=2e-Q_{xy},\qquad
 a(X'')-a(X)\le -Q_{xy}.
\]
Hence $a(X'')\le\tau(X'')-2q_H<\tau(X'')$. This strict inequality
is in the ordered weight field, including when the representation
has characteristic two. By~\eqref{eq:tax} the exchanged minor has
no support perfect matching and is singular. Lemma~\ref{lem:shear}
applies to all nonzero coefficients at once and preserves
nonsingularity on $X$. No prices, values or memberships change.
All tests thus survive the same shear, independently of their
choices of $G,v$. Induction over both passes proves the assertion.
\end{proof}

\subsection{One root and complete coverage}

Call the blossoms present just after repair \emph{old}. Let $J$ be
the set of their pending labels. All blossoms created during this
rebuilding are \emph{new}. Let $\mathcal N$ be the current set of
new labels. A label freed by expanding an old blossom may later name
a new one. It never re-enters $J$.

If $J$ is nonempty, select an inclusion-minimal $D$ in $J$ by the
fixed scan. Search inside $D$ with sole root $t_D$. Both endpoints of
each contact or growth edge lie in $D$, which excludes $b_D$. Matrix
operations and boundary tests still use the full instance. There
cannot be an augmentation, since one needs two distinct roots. At
the stop the list of limiting widths includes $q_D$. Perform the
internal dual step at the minimum of this list. Its width satisfies
$0<\delta\le q_D$. Discard the forest. Continue at $D$ if its price
is still positive. Otherwise expand $D$, remove its label from $J$,
and select the next minimal old blossom if one remains.

\begin{lemma}\label{lem:internal-coverage}
At every internal stop all nonroot blocks are forward blossom blocks.
Until its expansion each pending $H$ retains a witness for each of
its real pairs with the same choice of $G,v$ as after repair.
\end{lemma}
\begin{proof}
We prove the two claims together by induction over the rebuilding
steps. At the start of a step the state is ordinary, $J$ is upward
closed in the current containment forest, and all pending prices are
positive. Every new blossom is equipped, and every blossom maximal
among the new ones has positive price. We also require the stated
witnesses, with $X_H$ formed using the \emph{current} auxiliary
indices. Initially $\mathcal N$ is empty and the preceding lemmas
supply all witnesses.

By minimality of $D$ every strict descendant is new. By upward
closure every ancestor of $D$ is old. The maximal strict descendants
are therefore maximal among the new blossoms, so the preliminary
zero-price expansion scan does nothing. All routes needed by the
search are available. A wrap or merge takes nonroot blocks immediately
inside $D$. The new blossom excludes $t_D$ and is a strict descendant
even if it contains all real pairs of $D$. A graft operates in place
on a new blossom, and reverse growth changes only the forest.
The search preservation rules thus equip every new blossom, including
those in other branches, and preserve the order among pending
blossoms. The only old blossoms whose sets can gain auxiliary
vertices are $D$ and its ancestors. No old price changes in the search.

Fix a pending $H$. It is disjoint from $D$ or contains $D$.
In the disjoint case the local operations leave entries inside $H$,
its vertex values and its descendant prices unchanged. In the
containment case, inserting a blossom adds both of its auxiliary
indices to $X_H$. The two-index pivot recovers the old test, and the
new price is zero. A graft uses an auxiliary bud already in $X_H$,
so its restriction is an invertible congruence. These are the transfer
arguments of Lemma~\ref{lem:progress-transfer}, now applied to the
test in the possibly larger blossom $H$. Thus the witnesses are valid
at the stop.

During the dual step the matrix and the test sets stay fixed.
For $D\subseteq H$ the gap from~\eqref{eq:progress-gap} is
\[
 f_H=a_{t_H}+a(G)-a_v+\sum_{\substack{K\subsetneq H\\v\in K}}q_K .
\]
If $v\notin D$, then $H\ne D$ and every term stays fixed. Suppose
$v\in D$. Give its block in $D$ the sign $\eta=1$ if forward,
$\eta=-1$ if reverse, and $\eta=0$ if unreached. An exposed real pair
is unreached. Among the strict descendants of $D$ containing $v$,
only the maximal one can have a price change, giving total change
$\eta\delta$. When $H=D$, its tip loses $\delta$ and $q_D$ is
absent from the sum. When $D\subsetneq H$, its tip $t_H$ has fixed
value and $q_D$ in the sum loses $\delta$. The real values stay fixed.
In both cases
\[
                  \Delta f_H=(\eta-1)\delta .
\]
The gap was zero and must remain nonnegative by nonsingularity and
dual feasibility. As $\delta>0$, this forces $\eta=1$ and keeps
the gap zero, including the step that exhausts $q_D$.

For $H=D$ this puts one endpoint of each real pair in a forward
block at the stop. Blocks never split pairs and each nonroot block
contains a real pair. Thus every nonroot block is a forward blossom
block, and each top blossom gains $\delta$ in price.
This statement about the stop allows reverse growth during a search.
It also allows the limiting width to come from an edge between
different outlet sides, so several steps at $D$ may be necessary.

The step leaves internal slacks and strict descendant prices of
each new blossom fixed. The matrix is unchanged, so
Lemma~\ref{lem:route-transport} preserves all new routes. Every
maximal new blossom either gained $\delta$ inside $D$ or kept
its positive price in a disjoint branch.
If $q_D$ vanishes, expanding $D$ preserves all remaining new routes
because every ancestor of $D$ is pending. For a pending strict
ancestor $H$, both indices $b_D,t_D$ are in $X_H$. Removing this
zero-price pair preserves the test by the same Schur complement
argument as in Lemma~\ref{lem:internal-shift}. The new labels and
their mutual containment relations are unchanged, and $J\setminus
\{D\}$ is upward closed among the survivors. If $q_D$ remains
positive, the same site is still minimal. This completes the induction.
\end{proof}

\subsection{A single bound for all internal searches}

\begin{proposition}\label{prop:rebuild}
The entire rebuilding after one augmentation fits in a loop of
$5m+3$ iterations, each performing at most one search and dual step.
On exit every live blossom is equipped. The sets $S,F$ and the
lower bound~\eqref{eq:lower} are unchanged during rebuilding.
\end{proposition}
\begin{proof}
With $J,\mathcal N$ as above, put $j=|J|$, $u=|\mathcal N|$.
No new label is lost. Indeed, the initial expansion scan at each
search is ineffective by Lemma~\ref{lem:internal-coverage}, a graft
uses the same label, and the only expansion after the dual step
removes an old label. A wrap or merge adds one new label and retains
all labels it encloses.

For consecutive stops $A\to B$ at $D$, at each stop every strict descendant of
$D$ then present has score one because all maximal blocks are
forward. Every change of label count occurs strictly inside $D$.
Consequently
\[
                  u_B-u_A=\Phi(B)-\Phi(A).
\]
This identity is local to two stops at the same site. The count $u$
itself carries over to the next site.

Use an integer $k$ for the proof. Start each site with $k=2$.
After a step that continues the site set $k=1$ for the first stop
or for a strict increase since the preceding stop, and $k=0$ for
a tie. Reset $k=2$ whenever an old blossom is expanded. Consider
\begin{equation}\label{eq:pending-cost}
                     3j+2(m-u)+k .
\end{equation}
This is nonnegative since all labels occupy distinct positions.
The first continuing step lowers $k$ and cannot decrease $u$.
A later continuing step with strict increase raises $u$ by at least
one, while $k$ grows by at most one. In a tie the previous value of
$k$ must be one by Lemma~\ref{lem:progress-advance}, so it falls to
zero. Finally, a step expanding $D$ lowers $j$ by one, never lowers
$u$, and increases $k$ by at most two. Thus every step with a pending
label decreases~\eqref{eq:pending-cost} by at least one.

Initially $j\le m$, $u=0$ and $k=2$. The bound is therefore
$5m+2$ on steps with pending labels. A loop of length $5m+3$ suffices
with the state held fixed once $J$ is empty, including when no
old blossom survives repair. All remaining blossoms are then new and
equipped. The only root used in an internal search is a tip.
No operation changes $S,F$ or the values on $S$, which proves the
last assertion.
\end{proof}
\section{From the algorithm to a bounded execution}\label{sec:cost}

\subsection{A finite schedule}

It is now possible to replace each of the open-ended loops in
Algorithm~1 by a scan. We reserve $4n+2(x+y)+1$ positions for the two
sides, their leaves, and the dummy matrix. There are $12(n+x+y)+1$
slots each for buds, tips, and their two corresponding temporary copies.
The sum is $m=52n+50(x+y)+5$. Positions for the transient split
vertices cannot collide with the live auxiliary vertices. Indices are
tagged so that the first slot of a reserved bank exists even for the
empty problem.

The preparation for one search has $m$ iterations, each expanding one
zero-price top blossom if any exists. This suffices since expansion
deletes a label. Another $m$ iterations and a final readout suffice for
the forest by Section~\ref{sec:routes}. Proposition~\ref{prop:progress-rounds}
gives a scan of length $6m+3$ for a global interval.
Proposition~\ref{prop:rebuild} supplies a single scan of length $5m+3$
for the subsequent rebuilding, across all its sites.

\begin{proposition}\label{prop:finite}
A scan of $m$ outer iterations, each allowing a global interval
and, on augmentation, one pivot procedure and one rebuilding, computes
the solution of~\eqref{eq:pairs}.
\end{proposition}
\begin{proof}
With $h$ iterations left, retain either a justified failure or an
ordinary state with all blossoms equipped and $|S|\le h$. Initially
$|S_0|\le m$. Failure and a state with $S=\varnothing$ can be carried
forward unchanged. For a nonempty $S$ the interval terminates within
its allowance. An empty width list justifies failure by
Proposition~\ref{prop:fail}. Otherwise the decision is an augmentation.
By Proposition~\ref{prop:augrepair} and Proposition~\ref{prop:rebuild}
the new state is ordinary, all its blossoms are equipped and two roots
have disappeared. Thus $|S|\le h-1$. At $h=0$ any remaining state
satisfies the optimality criterion of Proposition~\ref{prop:lower}.
\end{proof}

\subsection{The elementary operations}

The formal cost model has two scalar sorts, tagged finite indices,
natural-number counters, Boolean values, products, sums, options,
records, masks and tables. A word carries a scalar, a discrete value
or a reference. Stored values are immutable. The operations on
$\mathbb K$ are $0,1,+,-,\times$, a zero test and guarded inversion.
A reciprocal first tests its input and uses the inverse only in the
nonzero branch. The operations on $\mathbb W$ are $0,+,-$, halving and
$\le$. All divisions by two of slacks take place in $\mathbb W$.
A table lookup reads one slot. A mask has one Boolean slot per index.
Taking a mask view of a Boolean table aliases precisely those slots.
A membership test reads one bit. A union, a symmetric difference
or a count is implemented by a loop over slots.

The remaining operations include index comparisons, successor,
predecessor, parity, tag operations, branches, reading and writing
slots, moves and loop control. Each elementary event costs one.
A product holds two slots with their reachable values. A record uses
the layout of its underlying product. If a table of length $\ell$ has
element layout of size $b$, its layout reserves $1+\ell(1+b)$ words.
The extra slot per entry permits a reference to the element. The
layout of a mask has size $1+\ell$.

A program is built from the listed instructions by pairing, sequential
composition, branching, tabulation and scans with an accumulator.
A scan visits a finite index range in order, passing the previous
result to the next iteration. In the compiled solver, its length is an affine expression in
$n,x,y$ with coefficients and constant in $\{0,\ldots,312\}$. Each
tagged segment has its own size expression. The enumeration visits
the intended indices once each. All loops have length at most $s=312N$.

\subsection{Observing time and space together}

In the Lean development \cite{Lean}, a term of type
$\lean{Code}\ o\ f$ is syntax indexed by a denotation $f$ and scalar
operations $o$. Its constructors provide no instruction for invoking an
arbitrary $f$. The relation $\lean{Exec}$ produces an execution
$(v,t,p)$ with result $v$, an ordered event list $t$ and a reservation
$p$ for temporary storage including retained output. The execution
evaluates a branch condition and the selected arm only. Tabulation
evaluates each cell once and writes it. The list is a mathematical
observation unavailable to the program.

Write $T(u),P(u)$ for the static time and workspace bounds of a program
$u$. An atomic instruction has bounds $(1,3)$ and a guarded reciprocal
has bounds $(3,3)$. For paired programs time adds with two writes.
Sequential composition adds one move. Both reserve the sum of the two
workspace bounds plus two. A Boolean test followed by a branch costs
the test, one event and the maximum of the arm bounds. A tag case uses
two events instead of one. Their workspace adds the test bound, three
words and the maximum arm bound. If $u$ is a cell or transition body,
$a$ initializes the accumulator and $b$ is its layout size, the loop
rules are
\begin{equation}\label{eq:loops}
\begin{aligned}
 T(\operatorname{tab}_{\ell} u)&=11+\ell(T(u)+4),\\
 P(\operatorname{tab}_{\ell} u)&=3+\ell(P(u)+1),\\
 T(\operatorname{scan}_{\ell}(a,u))&=T(a)+11+\ell(T(u)+3),\\
 P(\operatorname{scan}_{\ell}(a,u))&=P(a)+5+2b+P(u).
\end{aligned}
\end{equation}
Nine events evaluate the affine length. Starting and making the final
test cost two more even when $\ell=0$. The tabulation bound reserves
separate storage per cell. The scan keeps both old and new accumulator
layouts and reuses the body workspace.

\begin{lemma}[Execution]\label{lem:exec}
For every program $u$ of denotation $f$ and input $I$ there is a
unique finite execution $(v,t,p)$. It has $v=f(I)$, $|t|\le T(u)$
and $p\le P(u)$. The evaluator that omits the event list returns
$(v,|t|,p)$.
\end{lemma}
\begin{proof}
Induct on the syntax. Atomic instructions have fixed results and
events. For mask and record views the encoding and decoding maps are
mutual inverses, so the required alias has a unique value. A guarded
reciprocal has a unique branch. In a composition the first result
determines the input to the second subprogram. In a conditional the
test uniquely selects the arm. Concatenating the corresponding traces
and applying the storage rules gives the claimed bounds.

For a loop use a second induction on the finite enumeration. The empty
suffix gives a final test. In tabulation the head evaluation fixes
the stored value and the events for that cell. Each index occurs once,
so the resulting table is determined extensionally. In a scan the
head evaluation fixes the accumulator at the start of the suffix.
Summing the costs over the enumeration and respectively adding the
cell reservations or taking the maximum body reservation gives
\eqref{eq:loops}. Replacing concatenation by addition of lengths
in the same inductions proves the statement for the evaluator.
\end{proof}
\subsection{Accounting for the implementation}

The matrix and the table of blossom memberships each use $O(m^2)$
slots. For each blossom we store an ordered set and a family of
route masks indexed by outlets. These take $O(m^2)$ words per
blossom and $O(m^3)$ words in total. Each forest update can retain
the unmodified route tables by reference. It installs at most one new table of routes,
using a constant number of temporary tables. We give some details of the costs since the
distinction between updating one table and copying all tables is
important here.

\paragraph{A search.}
Finding a zero-price top blossom uses pairwise containment tests
of labels by membership of their buds, and expanding it uses a
two-coordinate Schur update. Each preparation iteration is quadratic.
At the start of the search we sum the separating prices to obtain all
distances in cubic time. Inserting a zero-price blossom keeps the old
distances. The new bud and tip have the same distances to each old
vertex, computable by one sum over the old blossoms per vertex.
Updating the distance table therefore takes quadratic time.
A growth into an existing blossom keeps the distances.

With this table, one can test tightness in constant time and select
the first contact or growth by a double scan. The forest records
owners, parent points, entries, and a table of the active order.
Chains are traced by following parents, at most $m$ times. For each arm the program builds a mask of its path points,
a map from each block on it to the corresponding path point, and
arrays of the old entry and outlet routes. It also builds the union
for the entire opposite arm. These preparations take quadratic time.
For each new route, a prefix or suffix of path points is selected by
the stored order. To decide the contribution of this segment at a
vertex, look up the path point of its owner, check its membership in
the segment and inspect the relevant old route bits with the endpoint
exceptions from Section~\ref{sec:route-merge}. This takes constant
work per cell, as implemented in \module{LaneCode}.
Pairwise tests construct the new order.
In particular the computation does not retrace an arm for every
cell of the route table. Insertion and grafting each update the
matrix by a constant number of operations per entry. This gives
quadratic time per forest step. The $m$ steps and the final readout,
the preparation, and even a direct scan of all pairs with fresh
distance sums for the dual width fit in cubic time per round.

\paragraph{An augmentation.}
Pruning unused zero-price blossoms takes at most $m$ two-coordinate
Schur updates, hence cubic time. We can order blossoms by counting, for each one, the number of
predecessors by size and index. This uses a table of sizes and
quadratic time. Each split and each repair shear takes at most
quadratic time, and there are only linearly many of them. To pivot
on a nonsingular principal set, find a nonzero off-diagonal entry
in its remaining restriction and pivot on that pair. The Schur
complement on the remaining set is nonsingular by~\eqref{eq:pivot}.
Continuing gives the requested principal pivot by composition, at
cubic cost. This includes allowance for a separate cubic pivot to
recover the original matching partners. Searches, pivots, repairs
and reconstruction all use the same fixed supply of coordinates.

\paragraph{Explicit certificates.}
The object named \lean{Prog} packages syntax for a given denotation
with a certificate $(d,c)$ that
\[
        T\le c s^d,\qquad P\le c s^{\min(3,d)},\qquad
        \text{number of syntax nodes}\le c,\qquad s=312N .
\]
It also certifies the common dimension parameters and the range bound
for every loop. A tabulation multiplies both time and space by at
most a linear factor, up to the overhead of~\eqref{eq:loops}.
Its body is required to have degree below three. A scan of a body
of degree $d$ and initializer of degree $e$ uses time degree
$\max(e,d+1)$, with space governed by the initializer, accumulator layout and
body. These rules require explicit numerical inequalities when a
coefficient or degree is enlarged. Both arms count toward syntax size.

\begin{center}
\small
\begin{tabular}{@{}llrr@{}}
\toprule
Operation & Lean declaration & $d$ & $c$\\
\midrule
Reduce both inputs & \lean{Compile.transform} &2&15\,000\\
One forest transition & \lean{Compile.tick} &2&300\,000\\
Search and decision or step & \lean{Compile.play} &3&640\,000\\
Augment and repair & \lean{Compile.augment} &3&70\,000\\
Global interval & \lean{Compile.interval} &4&645\,000\\
Rebuild all old blossoms & \lean{Compile.rebuild} &4&655\,000\\
One outer iteration & \lean{Compile.outer} &4&1\,380\,000\\
Solve the pair problem & \lean{Compile.solve} &5&1\,400\,000\\
Complete program & \lean{program} &5&1\,500\,000\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:finite} and the bijection in
Section~\ref{sec:reduce} give correctness for alternating input.
The code generator builds the last row of the table by composing
the input transformation, solver and decoding programs. The Lean
proof of each row applies the syntax bounds to the code that
computes its specified value. Lemma~\ref{lem:exec} now supplies a
unique execution with the stated answer and resource inequalities.
The input layout, including the three dimensions, contributes at most
$28s^3$ words by \lean{inputWords\_bound}. The size and execution
arguments use only the shapes of the inputs.

Finally, erase types, proofs and realized dimensions from the code.
The resulting \lean{Control} tree retains operation names, Boolean
literals, both arms of each branch, and the tagged range shapes and
affine expressions of the loops. Each loop body occurs once.
The proof of \lean{commonControl} uses the tree at rational scalar
types and dimensions $(0,0,0)$ as a representative. With the fields
and dimensions still variables, the Lean kernel checks definitional
equality to that representative. A zero test satisfying
$z(a)=\mathrm{true}\iff a=0$ induces decidable equality by testing
$a-b$. The compatibility proof identifies the primitives used in the
generator with those using this supplied test. Transport across this
equality preserves the tree and the bounds. Thus the solver and a
single erased tree are fixed before quantifying over the fields,
dimensions and data.
\end{proof}

\subsection{Scope of the bounds}

The space charge is a conservative reservation in a model with
reference sharing and reuse between iterations. It excludes proof
objects, the observational trace and the heap used by Lean to evaluate
mathematical functions. Uniformity refers to the specified erasure of
typed code. The theorem does not verify a compiler to a fixed-width
machine or bound bit complexity.

One further observation about rational \emph{weights} is useful and
is separate from the formal theorem. Let $D$ be the product of their
input denominators and $B$ the total binary encoding length. After $t$
elementary operations each weight scalar in reduced form has denominator dividing
$D2^t$ and magnitude at most $2^t\max(1,\max_e |w_e|)$, with the
maximum taken to be $1$ for empty input. This follows inductively
because only addition, subtraction and halving form new weight
scalars. Numerators and denominators therefore have $O(B+t+1)$ bits.
The argument gives no corresponding estimate for pivots over a
rational representation field.
\section{Guide to the formal proof}\label{sec:artifact}

The main theorem in the \href{\repo}{Lean project} is \href{\repo/blob/HEAD/LDMI/Main.lean}{\lean{LDMI.weighted\_ldmi}}.
Its conclusion first fixes an algorithm $A$ equal to \lean{solver}
and a control tree. Only then are the two scalar types, their structures,
the zero test and its correctness proof, the dimensions and the instance
quantified. The program itself receives the matrices, twists and weights
at run time.

\begin{center}
\small
\renewcommand{\arraystretch}{1.17}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.40\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Mathematical obligation & Lean modules and selected declarations\\
\midrule
Input and decoding, Sections~\ref{sec:intro}--\ref{sec:reduce}
 & \module{Input}, \module{Leaves}, \module{Lift}.
 \lean{Input.Spec} and \lean{Reduction.answer\_spec}\\
Regularity and lower bound, Section~\ref{sec:state}
 & \module{Det}, \module{Support}, \module{Pivot}, \module{Parity}.
 \lean{reg\_det} and \lean{Ordinary.bound}\\
Ordered routes and search, Section~\ref{sec:routes}
 & \module{Route}, \module{Merge}, \module{Boost}, \module{Search}.
 \lean{Boost.rigid} and \lean{Launch.search}\\
Width and infeasibility, Section~\ref{sec:dual}
 & \module{Stopped}, \module{Minimum}.
 \lean{Halt.no\_solution} and \lean{Halt.step}\\
Splitting and repair, Section~\ref{sec:augment}
 & \module{Split}, \module{Shift}, \module{Denominator}, \module{Augment}.
 \lean{Raw.denominator} and \lean{Boost.augment}\\
No consecutive ties, Section~\ref{sec:progress}
 & \module{Changes}, \module{Advance}, \module{Interval}.
 \lean{Follows.advance} and \lean{Waiting.interval}\\
Internal searches, Section~\ref{sec:internal}
 & \module{Covered}, \module{Allowance}, \module{Rebuild}.
 \lean{Stop.covered} and \lean{Repaired.rebuild}\\
Result and resource bounds, Section~\ref{sec:cost}
 & \module{Interpreter}, \module{Run}, \module{Compile}, \module{Uniform},
 \module{Main}. \lean{Code.run\_eq} and \lean{compute\_spec}\\
\bottomrule
\end{tabularx}
\end{center}

\clearpage
\subsection{Interpreting the formal statement}

The hypothesis \lean{Input.Good} in the correctness clause states
alternation of the two matrices. In \lean{Input.Spec}, the success
case compares the returned triple to every feasible triple. The
failure case rules out every such triple. Thus the two outcomes in
Example~\ref{ex:singleton} are distinguished in the specification itself.

The formal development uses the kernel condition \lean{Reg} for
principal tests and relates it to the determinant of the principal
submatrix in mathlib. For instance, \lean{Rigid.reg} derives
nonsingularity from a unique support perfect matching for an
alternating matrix. Lemma~\ref{lem:support} also evaluates the
determinant. The code stores sets of vertices for routes. The
matching witnesses used to prove uniqueness, the potentials used
to justify the schedule and the proof of eventual coverage are
absent from the input. The parity corollary and the observation on
rational weight encodings are mathematical consequences discussed here
separately from the public Lean theorem.

\subsection{Reproducing the proof}

The source, verification instructions and a copy of this paper are at
\begin{center}
\url{https://github.com/tomabou/WeightedLDMI}
\end{center}
Use the pinned Lean~4.28.0 toolchain and mathlib revision
\href{https://github.com/leanprover-community/mathlib4/commit/8f9d9cff6bd728b17a24e163c9402775d9e6a365}{\lean{8f9d9cff6bd7}}.
From the repository root, \href{\repo/blob/HEAD/scripts/verify.sh}{\lean{bash scripts/verify.sh}}
builds the proof, runs \href{\repo/blob/HEAD/Audit.lean}{\lean{Audit.lean}}
and \href{\repo/blob/HEAD/Checks.lean}{\lean{Checks.lean}}, and invokes
the Lean kernel replay tool. The audit rejects any axiom dependency of
the main theorem outside \lean{propext}, \lean{Classical.choice}
and \lean{Quot.sound}. The checks derive consequences for characteristic
two, conflicting twists and signed weights, and evaluate the empty input.
Neither check file is imported by the main theorem. The
\href{\repo/blob/HEAD/VERIFICATION.md}{verification record}
also maps section numbers in older source comments to this paper.

The SHA-256 digest of the repository's
\href{\repo/blob/HEAD/PROOF-SHA256SUMS}{\lean{PROOF-SHA256SUMS}}
manifest identifies the 168 Lean files and three toolchain and build
inputs used for this paper. The digest is
\begin{center}
\footnotesize\texttt{de9b1f38e2cff7d233f223b7fd26a077516481d123860f9a2110341f7c166604}
\end{center}

\paragraph{AI assistance.}
AI tools assisted with the mathematical arguments, Lean development,
manuscript preparation and consistency checks. The internal review compared the mathematical
exposition against the typed program and its proofs.
\phantomsection
\pdfbookmark[1]{References}{refs}

\end{document}